%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{05bd1f2f0a65c8e5931c50f94346862ed20e068f903154b2a055a24bd966829c}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\rep}[1]{\overline{#1}}
\newcommand{\ind}[1]{[\,#1\,]}
\DeclareMathOperator{\supp}{supp}

\newcommand{\Ie}{\mathcal I_e}
\newcommand{\bmap}[1]{b_{#1}}
\newcommand{\bres}[1]{\beta_{#1}}
\newcommand{\lw}[2]{w_{#1}(#2)}
\newcommand{\rd}[2]{D_{#1}(#2)}
\newcommand{\ordexp}[2]{\ell_{#1}(#2)}
\newcommand{\Poly}[1]{\mathcal P_{#1}}
\newcommand{\Aug}{I}
\newcommand{\AugQ}[2]{I^{#1}/I^{#2}}
\newcommand{\vp}{v_p}

\newcommand{\fd}[1]{\Delta_{#1}}
\newcommand{\md}[1]{\Delta^{#1}}
\newcommand{\gen}[1]{g_{#1}}
\newcommand{\iotaN}[1]{\iota_{#1}}
\newcommand{\ZX}{\Z[X_\bullet]}
\newcommand{\gp}[1]{\gamma(#1)}
\newcommand{\per}[1]{\rho_{#1}}
\newcommand{\mapf}[1]{M_{#1}}

\newcommand{\cf}[2]{[#1]_{#2}}
\newcommand{\Phit}[1]{\widetilde\Phi_{#1}}
\newcommand{\cprod}[2]{P_{#1,#2}}
\newcommand{\shift}[1]{S_{#1}}
\newcommand{\bq}[1]{\beta_{#1}}
\newcommand{\nodep}[1]{N_{#1}}
\newcommand{\rc}[3]{\rho(#1,#2,#3)}
\newcommand{\rmon}[3]{\mu(#1,#2,#3)}
\newcommand{\rmap}[2]{\mathcal R_{#1,#2}}
\DeclareMathOperator{\red}{red}
\newcommand{\wt}[1]{W_{#1}}
\newcommand{\lunits}[1]{U_{#1}}
\newcommand{\lnode}[1]{M_{#1}}
\DeclareMathOperator{\lres}{lres}
\DeclareMathOperator{\lred}{lred}
\DeclareMathOperator{\trunc}{tr}
\DeclareMathOperator{\truncq}{tq}
\newcommand{\lowf}[1]{L_{#1}}
\newcommand{\upf}[2]{U_{#1,#2}}
\newcommand{\lnum}[2]{N_{#1,#2}}
\newcommand{\Lift}[2]{\mathcal L_{#1,#2}}
\DeclareMathOperator{\lfac}{lf}
\newcommand{\Liter}[3]{\mathcal L^{#3}_{#1,#2}}

\DeclareMathOperator{\apply}{apply}
\DeclareMathOperator{\tlc}{tlc}
\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\fe}{fe}
\newcommand{\srem}[1]{\rho_{#1}}

\newcommand{\fib}[1]{F_{#1}}
\DeclareMathOperator{\mv}{mv}
\newcommand{\Tset}[1]{\mathcal T(#1)}
\DeclareMathOperator{\totlift}{tl}
\newcommand{\rootmap}[1]{M_{\psi_{#1}}}

\newcommand{\ilay}[2]{c(#1,#2)}
\newcommand{\act}[1]{A(#1)}
\newcommand{\mdig}[1]{m(#1)}
\newcommand{\lead}[2]{\lambda(#1,#2)}
\DeclareMathOperator{\ws}{ws}
\newcommand{\rootof}[2]{\widetilde Q_{#1,#2}}
\newcommand{\sroot}[2]{Q^{\pm}_{#1,#2}}
\newcommand{\Qr}[1]{Q_{#1}}

\newcommand{\rfun}[1]{\widehat{#1}}
\newcommand{\qfun}[1]{\varphi_{#1}}
\newcommand{\cmap}[1]{\widetilde{#1}}

\title{Roots of \texorpdfstring{$p$}{p}-torsion polynomials and the structure of truncated augmentation ideals of finite abelian \texorpdfstring{$p$}{p}-groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Roots of $p$-torsion polynomials and truncated augmentation ideals}

\hypersetup{
  pdftitle={Roots of p-torsion polynomials and the structure of truncated augmentation ideals of finite abelian p-groups},
  pdfauthor={Yifeng Li},
  pdfsubject={Let p be a prime, let G = Z/p\textasciicircum e(0) x ... x Z/p\textasciicircum e(n-1) with e(i) >= 1 for every i, let T = R/Z, and say that a map between abelian groups has degree at most k if all its (k+1)-fold finite differences vanish. For R >= 1 we determine the least degree of a p\textasciicircum(R-1)-th root of every nonzero map G -> T that vanishes at 0 and is annihilated by p. In the basis b(r)(x) = p\textasciicircum(-1) prod C(x(i), r(i)) mod 1, where 0 != r in N\textasciicircum n, r(i) < p\textasciicircum e(i) and 0 <= x(i) < p\textasciicircum e(i) represents x(i), the answer is the largest D(R,r) occurring with a nonzero coefficient, where D(R,r) is the sum of the r(i) plus, for each v = 1, ..., R-1, the largest of 0 and the numbers (p-1)p\textasciicircum a(i) over the i with r(i) > 0 and e(i) - a(i) <= v, and a(i) is the integer part of log\_p r(i) for r(i) > 0. For each k let l(k,r) be the largest R >= 1 with D(R,r) <= k, or 0 if there is none. We construct maps Q(r) of degree at most k and additive order p\textasciicircum l(k,r), with p\textasciicircum(l(k,r)-1) Q(r) = b(r) when l(k,r) >= 1, such that the group of maps G -> T of degree at most k vanishing at 0 is the direct sum of the cyclic groups they generate. For every integer m >= 1, their coordinates decide which maps of degree at most k are m times maps of degree at most k. By duality the same cyclic factors give the additive group I/I\textasciicircum(k+1), where I is the augmentation ideal of Z[G]. All results are formalised in Lean 4.},
  pdfkeywords={non-classical polynomials, polynomial maps, finite differences, roots of polynomial maps, finite abelian p-groups, augmentation ideal, integral group rings, cyclotomic polynomials, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $p$ be a prime, let $G=\Zm{p^{e_0}}\times\dots\times\Zm{p^{e_{n-1}}}$ with
$e_i\ge1$ for every $i$, let $\T=\R/\Z$, and say that a map between abelian groups has degree at most $k$ if all its
$(k+1)$-fold finite differences vanish. For $R\ge1$ we determine the least degree of a $p^{R-1}$-th root of
every nonzero map $G\to\T$ that vanishes at $0$ and is annihilated by $p$. In the basis
$\bmap r(x)=p^{-1}\prod_i\binom{\rep{x_i}}{r_i}\bmod1$, where $0\ne r\in\N^n$, $r_i<p^{e_i}$ and
$\rep{x_i}\in\{0,\dots,p^{e_i}-1\}$ represents $x_i$, the answer is the largest $\rd Rr$ occurring
with a nonzero coefficient, where
\[
\rd Rr=\sum_ir_i+\sum_{v=1}^{R-1}\max\bigl(\{0\}\cup\{(p-1)p^{a_i}:r_i>0,\ e_i-a_i\le v\}\bigr),
\qquad a_i=\fl{\log_pr_i}\quad(r_i>0).
\]
For each $k$ let $\ordexp kr$ be the largest $R\ge1$ with $\rd Rr\le k$, or $0$ if there is none.
We construct maps $\Qr r$ of degree at most $k$ and additive order $p^{\ordexp kr}$, with
$p^{\ordexp kr-1}\Qr r=\bmap r$ when $\ordexp kr\ge1$, such that the group of maps $G\to\T$ of
degree at most $k$ vanishing at $0$ is the direct sum of the cyclic groups they generate. For every
integer $m\ge1$, their coordinates decide which maps of degree at most $k$ are $m$ times maps of
degree at most $k$. By
duality the same cyclic factors give the additive group $\Aug/\Aug^{k+1}$, where $\Aug$ is the
augmentation ideal of $\Z[G]$. All results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Differences, Newton coefficients and period relations}\label{sec:defs}

\input{sections/defs}

\section{Interpolation and the cyclotomic lift}\label{sec:lift}

\input{sections/lift}

\section{Iteration and the critical coefficient}\label{sec:steps}

\input{sections/steps}

\section{From monomials to roots}\label{sec:maps}

\input{sections/maps}

\section{Choosing the lifts and separating leading terms}\label{sec:lead}

\input{sections/lead}

\section{The least degree of a root}\label{sec:roots}

\input{sections/roots}

\section{Generators and divisibility at fixed degree}\label{sec:poly}

\input{sections/poly}

\section{Polynomial groups and the augmentation ideal}\label{sec:dual}

\input{sections/dual}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that contain them. They are
declarations of batch \texttt{B0103} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}},
of the Lake project \texttt{papers/P0033/lean} of \cite{li2026math} and, where a row names them, of
Mathlib; the path of each file says which.

A path such as \texttt{B0103/Statements/Main.lean} denotes the file
\path{batches/B0103/B0103/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0103}, and the names in it are relative to the namespace \texttt{B0103}; thus a name
written \texttt{LiftData.foo} is the declaration \texttt{B0103.LiftData.foo}. The batch contains no
copies of modules of other batches and no libraries of other authors: its Lake project requires only
Mathlib, at the commit \texttt{fc4f59e5} recorded in its file \path{lake-manifest.json}. The files
\path{RingTheory/Polynomial/Eisenstein/IsIntegral.lean} and \path{Data/Nat/Multiplicity.lean} are
the files \path{Mathlib/RingTheory/Polynomial/Eisenstein/IsIntegral.lean} and
\path{Mathlib/Data/Nat/Multiplicity.lean} of Mathlib at that commit, and the names in them are full
names. A path such as \texttt{P0033/Theorems.lean} denotes the file
\path{papers/P0033/lean/P0033/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0033}; this Lake project requires Mathlib and batch \texttt{B0103}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex

Let $A$ and $B$ be abelian groups and $k\in\N$. A map $P\colon A\to B$ has degree at most $k$ if
$\fd{h_0}\fd{h_1}\cdots\fd{h_k}P=0$ for all $h_0,\dots,h_k\in A$, where $\fd hf(x)=f(x+h)-f(x)$.
For $A$ a vector space over $\F_p$ this is the notion of a non-classical polynomial of degree at most
$k$ used by Tao and Ziegler in the inverse theorem for the Gowers norms over finite fields of low
characteristic \cite[Definition~1.2, p.~2]{TaoZiegler2012}. For values in $\T=\R/\Z$,
Lemma~1.7(iii) of \cite[p.~3]{TaoZiegler2012} writes every map $P\colon\F_p^n\to\T$ of degree at
most $k$ as $P(x)=\alpha+\sum c_{i,j}\abs{x_1}^{i_1}\cdots\abs{x_n}^{i_n}/p^{j+1}\bmod1$, the sum
over $i\in\{0,\dots,p-1\}^n$ and $j\ge0$ with $0<i_1+\dots+i_n\le k-j(p-1)$, with unique
$\alpha\in\T$ and $c_{i,j}\in\{0,\dots,p-1\}$, where $\abs{x}\in\{0,\dots,p-1\}$ is the
representative of $x\in\F_p$. Part (v) of the same lemma states that $P\mapsto pP$ maps the
polynomials of degree at most $k$ onto those of degree at most $\max(k-p+1,0)$, and in Remark~1.9
they call the ability to take $p$-th roots while losing exactly $p-1$ in the degree the exact roots
property \cite[Remark~1.9, pp.~3--4]{TaoZiegler2012}.

Jamneshan, Shalom and Tao recall that earlier arguments over $\F_p^\omega$ rested on classifying the
gap between $\operatorname{Poly}_{\le k}$ and $m\operatorname{Poly}_{\le k}$, that is, on taking
$m$-th roots while raising the degree as little as possible, and they remark that they do not have a
tractable description of $m\operatorname{Poly}_{\le k}((\Z/4\Z)^N)$ for general $m$, $k$, $N$
\cite[Section~6, p.~40]{JamneshanShalomTao2026}. In footnote~13 on the same page they note that on
$\Z/4\Z$ multiplication by $2$ can lower the degree by $0$, $1$, $2$ or $3$.

The cyclic group $\Zm4$ shows what changes once $p^2$ divides the exponent. Let
$\bmap1(x)=\rep x/2\bmod1$ for $x\in\Zm4$, where $\rep x\in\{0,1,2,3\}$ is the representative of
$x$; this is the map $\bmap r$ of \cref{def:objects} for $p=2$, $n=1$, $e=(2)$ and $r=(1)$, and
$\rd1r=\rd2r=1$, $\rd3r=2$. For $R=1,2,3$ the least $k\in\N$ for which some map
$Q\colon\Zm4\to\T$ of degree at most $k$ satisfies $2^{R-1}Q=\bmap1$ is $1$, $1$ and $2$: the
square root costs no degree and the fourth root costs one; the map
$x\mapsto\rep x/8+\binom{\rep x}2/4\bmod1$ has degree at most $2$, and $4$ times it is $\bmap1$. These optimal roots cannot be taken as
successive halves of each other: there are no maps $Q_1,Q_2,Q_3\colon\Zm4\to\T$ with $Q_1=\bmap1$,
$2Q_2=Q_1$, $2Q_3=Q_2$, $Q_1$ and $Q_2$ of degree at most $1$ and $Q_3$ of degree at most $2$.
Indeed, for such maps let $g\in\Zm4$ with $\rep g=1$ and put $q_t=Q_3(tg)$ for $t\in\N$, so that
$q_4=q_0$. The threefold differences of $Q_3$ with step $g$ at $0$ and at $g$ and the twofold
difference of $Q_2=2Q_3$ with step $g$ at $0$ vanish, that is, $E_0=q_3-3q_2+3q_1-q_0=0$, $E_1=q_0-3q_3+3q_2-q_1=0$ and
$F_0=2q_2-4q_1+2q_0=0$; since $-3E_0-E_1-3F_0=4q_1-4q_0$, this gives
$\bmap1(g)=4Q_3(g)=4Q_3(0)=\bmap1(0)$, whereas $\bmap1(g)=1/2\bmod1$ and $\bmap1(0)=0$. This is
why the generators in \cref{thm:structure} are chosen afresh for each degree $k$.

This paper determines the least degree of a $p^{R-1}$-th root of every combination of the basic
maps $\bmap r$ below on every finite product $G$ of cyclic $p$-groups (\cref{thm:least-degree}) and, at each fixed
degree $k$, the group of maps of degree at most $k$, the subgroup of its $m$-th multiples for every
integer $m\ge1$, and the quotient $\Aug/\Aug^{k+1}$ of the augmentation ideal of the integral group ring
(\cref{thm:structure}).

We use $\N=\{0,1,\dots\}$, $a\tm b=\max(a-b,0)$ for $a,b\in\N$, and $\ind C\in\{0,1\}$ for the
indicator of a condition $C$. Intervals $[a,b]$ and $[a,b)$ are intervals of integers. Empty sums are
$0$, empty products are $1$, and a supremum in $\N$ over the empty set is $0$.

\begin{definition}\label{def:objects}
Let $p,n\in\N$ and $e\in\N^n$; coordinates are indexed by $i\in\{0,\dots,n-1\}$.
\begin{enumerate}[label=(\alph*)]
\item $G=\Zm{p^{e_0}}\times\dots\times\Zm{p^{e_{n-1}}}$, and for $x\in G$,
$\rep{x_i}\in\{0,\dots,p^{e_i}-1\}$ is the representative of $x_i$; for modulus $p^{e_i}=0$ we put
$\Zm0=\Z$ and $\rep{x_i}=\abs{x_i}$. Put $E=\max_ie_i$, with $E=0$ if
$n=0$. For abelian groups $A$ and $B$ and $k\in\N$, a map $P\colon A\to B$ has degree at most $k$ if
$\fd{h_0}(\fd{h_1}(\cdots\fd{h_k}P\cdots))(x)=0$ for all $h_0,\dots,h_k,x\in A$.
\item $\Ie=\{r\in\N^n:r\ne0,\ r_i<p^{e_i}\text{ for all }i\}$, and for $r\in\N^n$ the map
$\bmap r\colon G\to\T$ is $\bmap r(x)=p^{-1}\prod_i\binom{\rep{x_i}}{r_i}\bmod1$ if $p\ne0$, and
$\bmap r=0$ if $p=0$.
\item For $r\in\N^n$ let $a_i$ be the largest $a\in\N$ with $p^a\le r_i$ if $p\ge2$ and $r_i>0$, and $a_i=0$ otherwise. For $v\in\N$ let
$\lw vr$ be the largest of the numbers $(p-1)p^{a_i}$ over the $i$ with $r_i>0$ and
$e_i\tm a_i\le v$, and $\lw vr=0$ if there is no such $i$. For $R\in\N$ put
\[
\rd Rr=\sum_ir_i+\sum_{1\le v<R}\lw vr .
\]
For $k\in\N$ let $\ordexp kr$ be the largest $R\in\{0,\dots,k+E\}$ with $\rd Rr\le k$, and
$\ordexp kr=0$ if there is none.
\item For an abelian group $A$, $\Z[A]$ is the group ring with basis $[x]$, $x\in A$, and the
augmentation ideal $\Aug\subseteq\Z[A]$ is the kernel of the ring homomorphism $\Z[A]\to\Z$ with
$[x]\mapsto1$ for all $x$. For $a,b\in\N$, $\AugQ ab$ denotes the additive group $\Aug^a$ modulo
$\Aug^a\cap\Aug^b$; for $a=1$ and $b=k+1$ we write $\Aug/\Aug^{k+1}$.
\end{enumerate}
\end{definition}

The calligraphic $\Ie$ is a set of indices and $\Aug$ is an ideal. For $p$ prime and $r\in\Ie$, $\ordexp kr$ is the largest
$R\ge1$ with $\rd Rr\le k$, or $0$ if there is none (\cref{lem:order-exponent}(b)). We write $\Poly k$
for the group of maps $G\to\T$ of degree at most $k$ (\cref{sec:differences}).

\paragraph{The least degree of a root.} For $\lambda_r\in\Zm p$ let
$\rep{\lambda_r}\in\{0,\dots,p-1\}$ be its representative.

\begin{theorem}\label{thm:least-degree}
Let $p$ be prime, $n\in\N$ and $e\in\N^n$ with $1\le e_i$ for every $i$ and
$e_0\le e_1\le\dots\le e_{n-1}$. Let $R\ge1$ and let $\lambda\colon\N^n\to\Zm p$ with
$\lambda_r\ne0$ for some $r\in\Ie$. Then
\[
M=\max\{\rd Rr:r\in\Ie,\ \lambda_r\ne0\}
\]
is the least element of the set of $k\in\N$ for which there is a map $Q\colon G\to\T$ of degree at
most $k$ with
\[
p^{R-1}Q=\sum_{r\in\Ie}\rep{\lambda_r}\,\bmap r.
\]
\end{theorem}

The same $M$ is the least degree of a root on $G\times K$ for every abelian group $K$, finite or
not: a map $Q\colon G\times K\to\T$ of degree at most $k$ with
$p^{R-1}Q(x,y)=\sum_{r\in\Ie}\rep{\lambda_r}\bmap r(x)$ for all $(x,y)$ restricts to the map
$x\mapsto Q(x,0)$ on $G$, and a root $Q$ on $G$ gives the map $(x,y)\mapsto Q(x)$ on $G\times K$, both
of degree at most $k$, so the two sets of $k$ coincide.

In the construction of the roots, the weight $\lw vr$ is the degree paid in layer $v$ for one
further factor $p$: of the prices $(p-1)p^{a_i}$ of the coordinates $i$ with $r_i>0$ and
$e_i\tm a_i\le v$, only the largest is paid. The upper bound comes from maps $\sroot rR$ of degree at
most $\rd Rr$ with $p^{R-1}\sroot rR=\bmap r$ (\cref{cor:root-maps}). The lower bound comes from the
maps $\rootof rR=\pm\sroot rR$ of \cref{sec:lead}: for distinct pairs $z=(r_z,R_z)$ with $r_z\in\Ie$,
$R_z\ge1$, and integers $\gamma(z)$ prime to $p$, the sum $F=\sum_z\gamma(z)\rootof{r_z}{R_z}$ has
$\md\alpha F(0)\ne0$ for some $\alpha\in\N^n$ with $\abs\alpha=\max_z\rd{R_z}{r_z}$
(\cref{thm:no-cancellation}(a)). The right-hand sides of
\cref{thm:least-degree} are killed by $p$ (\cref{prop:binomial}(a)); for $k\in\N$, the maps
$P\colon G\to\T$ of degree at most $k$ with $P(0)=0$ and $pP=0$ are exactly the sums
$\sum_{r\in\Ie,\ \sum_ir_i\le k}c_r\bmap r$ with $0\le c_r<p$, and the exact degrees of $\bmap r$
and of the roots constructed in the proof are those of \cref{sec:roots}.

For $G=\F_p^n$, that is $e_i=1$ for all $i$, the unique representation of
\cite[Lemma~1.7(iii)]{TaoZiegler2012} quoted above, written in the monomials
$\abs{x_1}^{i_1}\cdots\abs{x_n}^{i_n}/p^{j+1}$ instead of the maps $\bmap r$, is the direct
predecessor of \cref{thm:least-degree,thm:structure}, and the upper bound of its part (v) is the
direct predecessor of the upper bound in \cref{thm:least-degree}. Schauz shows that the polyfracts inducing maps
$\Zm{p^{\alpha_1}}\times\dots\times\Zm{p^{\alpha_n}}\to\Zm{p^\beta}$ have degree at most
$\sum_jp^{\alpha_j}-n+(\beta-1)(p-1)p^{\alpha_{\max}-1}$, $\alpha_{\max}=\max_j\alpha_j$, and that
this bound is best possible \cite[Theorem~3.9, p.~18]{Schauz2014}; by his interpolation theorem
every such map is induced by a polyfract \cite[Theorem~3.8]{Schauz2014}. That is a maximum over all
maps into a cyclic $p$-group, whereas \cref{thm:least-degree} fixes the map $p^{R-1}Q$ and minimises
the degree over its roots $Q$.

\begin{remark}\label{rem:specialisations}
Let $p,n\in\N$, $e\in\N^n$, $r\in\Ie$ and $R,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $e_i=1$ for every $i$, then $\rd Rr=\sum_ir_i+(R\tm1)(p-1)$.
\item Let $p$ be prime, $n>0$ and $1\le e_i$ for every $i$, and put $t_i=p^{e_i}-1$. Then $t\in\Ie$,
$\rd Rr\le\rd Rt$, and $\rd Rt=\sum_i(p^{e_i}-1)+(R\tm1)(p-1)p^{E-1}$; for $R\ge1$ this is the bound of
\cite[Theorem~3.9]{Schauz2014} with $\alpha=e$ and $\beta=R$.
\item Let $p$ be prime and $n=1$, and write $a=a_0$. Then
$\rd Rr=r_0+\bigl((R+a)\tm e_0\bigr)(p-1)p^a$, and $\ordexp kr=e_0-a+\fl{(k-r_0)/((p-1)p^a)}$ if
$r_0\le k$, $\ordexp kr=0$ otherwise.
\item Let $p=2$ and $e_i=2$ for every $i$. If $r_i\ge2$ for some $i$, then
$\rd Rr=\sum_ir_i+2(R\tm1)$, and $\ordexp kr=1+\fl{(k-\sum_ir_i)/2}$ if $\sum_ir_i\le k$. If $r_i\le1$
for every $i$, then $\rd Rr=\sum_ir_i+(R\tm2)$, and $\ordexp kr=k-\sum_ir_i+2$ if $\sum_ir_i\le k$.
\end{enumerate}
\end{remark}

Each value follows from \cref{def:objects}. In (a) every $i$ with $r_i>0$ has $a_i=0$, so
$\lw vr=p-1$ for $v\ge1$. In (b), $a_i=e_i-1$ at $t$, so $\lw vt=(p-1)p^{E-1}$ for $v\ge1$, and
$r_i\le t_i$ and $\lw vr\le\lw vt$ for every $r\in\Ie$ and $v\ge1$, since $a_i\le e_i-1$. In (c), $\lw vr=(p-1)p^a$ for
$v\ge e_0-a$ and $\lw vr=0$ otherwise. In (d) every $a_i$ is $0$ or $1$; a coordinate with
$r_i\ge2$ has price $2$ from $v=1$ on, while if every $r_i\le1$ the price is $1$ from $v=2$ on. The
values of $\ordexp kr$ follow by \cref{lem:order-exponent}(b).

\needspace{24\baselineskip}
\paragraph{Maps of bounded degree and the augmentation ideal.} For maps $f,g\colon G\to\T$ and
$m\in\N$, $f-g$ and $mf$ are taken pointwise, $P-P(0)$ is $P$ minus the constant map with value
$P(0)$, and the additive order of $f$ is its order in the group of all maps $G\to\T$. We write
$\vp(m)$ for the exponent of $p$ in $m\ge1$.

\begin{theorem}\label{thm:structure}
Let $p$ be prime, $n\in\N$ and $e\in\N^n$ with $1\le e_i$ for every $i$ and
$e_0\le e_1\le\dots\le e_{n-1}$, and let $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item There is a family $(\Qr r)_{r\in\N^n}$ of maps $\Qr r\colon G\to\T$ with the following
properties.
\begin{enumerate}[label=(\arabic*)]
\item For every $r\in\Ie$, $\Qr r$ has degree at most $k$, $\Qr r(0)=0$, the additive order of
$\Qr r$ is $p^{\ordexp kr}$, and $p^{\ordexp kr-1}\Qr r=\bmap r$ if $\ordexp kr\ge1$.
\item For every map $P\colon G\to\T$ of degree at most $k$ with $P(0)=0$ there is exactly one
$A\colon\N^n\to\N$ with $A_r=0$ for $r\notin\Ie$, $A_r<p^{\ordexp kr}$ for $r\in\Ie$ and
$P=\sum_{r\in\Ie}A_r\Qr r$.
\item For every $m\ge1$, every map $P\colon G\to\T$ of degree at most $k$ and every
$A\colon\N^n\to\N$ with $P-P(0)=\sum_{r\in\Ie}A_r\Qr r$, there is a map $S\colon G\to\T$ of degree
at most $k$ with $mS=P$ if and only if $p^{\min(\vp(m),\ordexp kr)}$ divides $A_r$ for every
$r\in\Ie$.
\end{enumerate}
\item There is an additive isomorphism from $\Aug/\Aug^{k+1}$, for the augmentation ideal $\Aug$ of
$\Z[G]$, onto $\prod_{r\in\Ie}\Zm{p^{\ordexp kr}}$.
\end{enumerate}
\end{theorem}

For $e\in\N^n$ with $1\le e_i$ for every $i$ in any
order, the conclusion of \cref{thm:least-degree} holds for maps on $G$ and for maps on $G\times K$,
with any abelian group $K$, and the conclusions (a) and (b) of \cref{thm:structure} hold for every
$k\in\N$, since a
permutation $\sigma$ with $e\circ\sigma$ monotone carries maps, degrees, $\Ie$, $\bmap r$,
$\rd Rr$, $\ordexp kr$ and $\Aug/\Aug^{k+1}$ along $x\mapsto x\circ\sigma$ and $r\mapsto r\circ\sigma$.

If $e$ is monotone, the hypothesis $1\le e_i$ can be dropped from both theorems, and from
\cref{thm:least-degree} also the hypothesis on $\lambda$, with $M=0$ if $\lambda_r=0$ for every
$r\in\Ie$; this form of \cref{thm:least-degree} holds for maps on $G\times K$ as well.

\paragraph{Generators.} The group of the maps of degree at most $k$ vanishing at $0$ is isomorphic to
$\prod_{r\in\Ie}\Zm{p^{\ordexp kr}}$ and has order $p^{\sum_{r\in\Ie}\ordexp kr}$
(\cref{sec:dual}); its exponent is $p^L$ with $L=\max_{r\in\Ie}\ordexp kr$ ($L=0$ if $\Ie=\emptyset$, and $L=E+\fl{(k-1)/(p-1)}$ if $n>0$ and $k\ge1$), and its factor at $r$
is nontrivial exactly when $\sum_ir_i\le k$ (\cref{cor:exponent}). Mahammed presents the complex $K$-ring of the lens space
$L^d(p)$ as $\Z[\xi]/\bigl((1-\xi)^{d+1},\xi^p-1\bigr)$ \cite[Proposition~2.2.3]{Mahammed1975} and, for
$p$ prime, decomposes the reduced group of $L^d(p^s)$ explicitly into cyclic groups
\cite[Th\'eor\`eme~2.3.6]{Mahammed1975}. For the lens space $L^d(p^s)$, Yanagida writes the reduced
$K$-group as a direct sum of $\min(d,p^s-1)$ cyclic groups whose orders he gives explicitly
\cite[Theorem~6.1, p.~536]{Yanagida1976}. For $G$ and $H$ cyclic
$p$-groups, Hrycaj classifies explicitly up to isomorphism the module $\Phi_k(G,H)$ of polynomial
maps $G\to H$ of degree at most $k$ \cite{Hrycaj1987}, a setting with $n=1$ and a cyclic target in
place of $\T$; for $n=1$ the exponents $\ordexp kr$ are those of \cref{rem:specialisations}(c).

\paragraph{Multiples.} Clause (a)(3) decides from the digits of $P-P(0)$ whether a map $P$ of degree
at most $k$ is $m$ times a map of degree at most $k$: only $\vp(m)$ enters, and for $p\nmid m$ every
such $P$ is a multiple (\cref{cor:exponent}(c)). Since $m\Poly k\subseteq\Poly k$
(\cref{sec:differences}), (a)(3) describes the subgroup $m\Poly k$ for every $m\ge1$ and $k\in\N$.
For $p=2$, $n=N$ and $e_0=\dots=e_{N-1}=2$, that is $G=(\Z/4\Z)^N$ with $N$ finite, these are the
groups of the remark of Jamneshan, Shalom and Tao \cite[Section~6, p.~40]{JamneshanShalomTao2026}
quoted above, and their exponents $\ordexp kr$ are those of \cref{rem:specialisations}(d).

\paragraph{The augmentation quotient.} The proof of part (b) pairs $\Aug/\Aug^{k+1}$ with the maps of (a): for all abelian groups
$A$ and $B$, the maps $A\to B$ of degree at most $k$ vanishing at $0$ correspond to the additive
maps $\Aug/\Aug^{k+1}\to B$ (\cref{cor:duality}), and the values at $z\in\Aug/\Aug^{k+1}$ of the
additive maps that correspond to the $\Qr r$ give the isomorphism of (b), once a second separation
argument shows that every point of the product is attained.
For $p$ prime and $n=0$ the set $\Ie$ is empty, so no $\lambda$ satisfies the hypothesis of
\cref{thm:least-degree}, and both $\Aug/\Aug^{k+1}$ and the product in \cref{thm:structure}(b) are
trivial. For $k=0$ every $\ordexp0r$ with $r\in\Ie$ is $0$ (\cref{cor:exponent}(b)); accordingly, for
all abelian groups $A$ and $B$, the only map $A\to B$ of degree at most $0$ vanishing at $0$ is $0$,
and $\Aug/\Aug^1$ is trivial for the augmentation ideal $\Aug$ of $\Z[A]$.

\paragraph{The idea of the proof.} A map $G\to\T$ is built by prescribing its differences at $0$:
an additive functional $\psi$ on $\ZX$ that vanishes on the period relations $\per i$ defines a map
$\mapf\psi\colon G\to\T$ with $\md\alpha\mapf\psi(0)=\psi(X^\alpha)$ (\cref{prop:functional}). A
$p^{R-1}$-th root of $\bmap r$ of degree $\rd Rr$ is then a choice of integers on the monomials,
divided by $p^R$, that vanish above the degree, satisfy the period relations modulo $p^R$ and, after
multiplication by $p^{R-1}$, give the differences $\md\alpha\bmap r(0)$ (\cref{prop:binomial}(c)). These
integers are obtained digit by digit: we apply interpolation, shifts and cyclotomic lifts to the
monomials and take the resulting constant coefficients (\cref{sec:lift,sec:maps}). Applying the same
operations to the multiples of the period relations shows that their constant coefficients vanish
modulo the required power of $p$ (\cref{prop:root-maps}). A lift at digit $\ell$ lengthens a block of shifted cyclotomic factors by one,
which forces one further factor $p$ in the constant term, and costs $\wt\ell=(p-1)p^\ell$ in
$X$-adic order (\cref{prop:lift}). \Cref{sec:steps} follows divisibility, order and lowest
coefficient through a chain of such operations (\cref{prop:critical}), \cref{sec:maps} turns admissible
data into maps (\cref{prop:root-maps}), and \cref{sec:lead} chooses the data for $(r,R)$ so that the
degree is $\rd Rr$ (\cref{cor:root-maps}). For the lower bound, \cref{sec:lead}
attaches to $(r,R)$ a leading exponent $\alpha$, of order $\rd Rr$, at which the difference of the
root survives, and shows that $\alpha$ and the first layer used determine $(r,R)$
(\cref{prop:recover}); so in a combination of such roots of equal degree with coefficients prime to
$p$ some difference of top order survives (\cref{thm:no-cancellation}(a)). \Cref{sec:roots} expands
every map vanishing at $0$ and killed by $p^R$ in these roots (\cref{prop:expansion}) and proves
\cref{thm:least-degree}; \cref{sec:poly} proves \cref{thm:structure}(a) and \cref{sec:dual}
proves \cref{thm:structure}(b).

\paragraph{Formal verification.} Every statement of this paper is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0103}{\texttt{B0103}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where the results \texttt{R0240} and \texttt{R0241}
are \cref{thm:least-degree}, stated there for maps on $G\times K$ with $K$ finite, and
\cref{thm:structure}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0033/lean}{\texttt{papers/P0033/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex

This section sets up the finite differences on $G$, the Newton coefficients of the maps $\bmap r$,
the polynomial model of maps $G\to B$ and the pairing of maps of bounded degree with the
augmentation ideal. Throughout, $p\in\N$, $n\in\N$ and $e\in\N^n$; the coordinates of $\N^n$ and of
$G$ are indexed by $i\in\{0,\dots,n-1\}$, and $\rep{x_i}$ is the representative of
$x_i\in\Zm{p^{e_i}}$ fixed in \cref{sec:intro}. The hypotheses on $p$ are stated with each result.

\subsection{Differences on \texorpdfstring{$G$}{G}}\label{sec:differences}

Let $A$ and $B$ be abelian groups. For $h\in A$ and $f\colon A\to B$ let $\fd hf(x)=f(x+h)-f(x)$.
For $i<n$ let $\gen i\in G$ have $i$-th coordinate $1$ and all other coordinates $0$. For
$\alpha\in\N^n$ put $\abs\alpha=\sum_i\alpha_i$, write $\alpha\le\beta$ for the coordinatewise order
and $1_i\in\N^n$ for the $i$-th unit vector, and for $f\colon G\to B$ let
$\md\alpha f=\fd{\gen0}^{\alpha_0}(\fd{\gen1}^{\alpha_1}(\cdots\fd{\gen{n-1}}^{\alpha_{n-1}}f\cdots))$.
For $N\ge1$, $\iotaN N\colon\Zm N\to\T$ is the injective additive map $j\mapsto j/N$. For
$r\in\N^n$ the map $\bres r\colon G\to\Zm p$ is $\bres r(x)=\prod_i\binom{\rep{x_i}}{r_i}\bmod p$.
The following standard facts follow from the definitions.
\begin{enumerate}[label=(\roman*)]
\item For $a,b,h\in A$ and $f,g\colon A\to B$: $\fd a\fd bf=\fd b\fd af$,
$\fd h(f+g)=\fd hf+\fd hg$, $\fd h0=0$, $\fd0f=0$ and $\fd{a+b}f=\fd af+\fd bf+\fd a\fd bf$. For
every $k\in\N$ the maps $A\to B$ of degree at most $k$ form a subgroup of $B^A$ that contains the
constant maps and is closed under multiplication by elements of $\N$ and of $\Z$ and under finite
sums; a map of degree at most $k$ has degree at most $l$ for every $l\ge k$; and if
$\phi\colon A'\to A$ is additive and $f$ has degree at most $k$, then so has $f\circ\phi$.
\item For $f\colon G\to B$, $\alpha,\beta\in\N^n$, $i<n$ and $m\in\N$: $\md0f=f$,
$\md{\alpha+\beta}f=\md\alpha\md\beta f$, $\md{1_i}f=\fd{\gen i}f$, $\md{m1_i}f=\fd{\gen i}^mf$,
$\fd h\md\alpha f=\md\alpha\fd hf$ for $h\in G$, and $f\mapsto\md\alpha f$ is additive. If
$\abs\alpha=j+1$, then $\alpha=1_i+\beta'$ for some $i<n$ and $\beta'\in\N^n$ with
$\abs{\beta'}=j$. Finally $\md\alpha f=\fd{h_1}\cdots\fd{h_{\abs\alpha}}f$ for the sequence formed by
$\alpha_0$ copies of $\gen0$, followed by $\alpha_1$ copies of $\gen1$, and so on.
\end{enumerate}

\begin{lemma}\label{lem:criterion}
Let $p\ne0$, let $B$ be an abelian group, $f\colon G\to B$ and $j,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $f$ has degree at most $k$ if and only if $\md\alpha f=0$ for every $\alpha\in\N^n$ with
$\abs\alpha=k+1$.
\item If $\md\alpha f(0)=0$ for every $\alpha\in\N^n$ with $\abs\alpha\ge j$, then $\md\alpha f=0$
for every $\alpha$ with $\abs\alpha=j$. For $j=0$ the conclusion says $f=0$.
\item If $f$ has degree at most $k$ and $\abs\alpha\ge k+1$, then $\md\alpha f=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $V_j(f)$ for the condition that $\md\alpha f=0$ whenever $\abs\alpha=j$; then $V_j$ is closed
under sums, and $V_0(f)$ means $f=\md0f=0$. By \cref{sec:differences}(ii), $V_j(f)$ implies $V_{j+1}(f)$, which gives (c)
from (a), and a map of degree at most $k$ satisfies $V_{k+1}$. Conversely we show by induction over
$h=\sum_i\rep{h_i}\gen i$ that for all $j$ and $f$, $V_{j+1}(f)$ implies $V_j(\fd hf)$. For $h=0$,
$\fd0f=0$; for $h=\gen i$, $\md\beta\fd{\gen i}f=\md{1_i+\beta}f$. If the claim holds for $a$ and
$b$, then $\fd{a+b}f=\fd af+\fd bf+\fd a\fd bf$, and $V_j(\fd bf)$ gives
$\md\beta\fd a\fd bf=\fd a\md\beta\fd bf=0$ for $\abs\beta=j$. Applied $k+1$ times this turns
$V_{k+1}(f)$ into $V_0$ of a $(k+1)$-fold difference, that is, into its vanishing; this is (a). For
(b) let $\abs\alpha=j$ and $g=\md\alpha f$, so that $\md\beta g(0)=0$ for every $\beta$. From
$\md\beta g(y+\gen i)=\md{1_i+\beta}g(y)+\md\beta g(y)$ the vanishing of all $\md\beta g$ at $y$
passes to $y+\gen i$, and induction over the generators gives it everywhere.
\end{proof}

\subsection{Newton coefficients}\label{sec:newton}

Suppose $p$ is prime. On a coordinate $\Zm{p^m}$ the representative of $t+1$ is $\rep t+1$ except at
the wrap $\rep t=p^m-1$. There the right side $\binom{\rep t}{s+1}+\binom{\rep t}{s}$ of Pascal's
identity is $\binom{p^m}{s+1}$, whereas $\binom{\rep{t+1}}{s+1}=0$. These agree modulo $p$ when $0<s+1<p^m$, since then $p$ divides $\binom{p^m}{s+1}$. This is why the maps $\bmap r$, whose values are taken modulo $1$ after division by $p$,
behave under differences like binomial coefficients, and why the coefficients of a map $g\colon G\to\T$ with $g(0)=0$
killed by $p$ can be read off from its differences at $0$.

\begin{proposition}\label{prop:binomial}
Let $r\in\N^n$.
\begin{enumerate}[label=(\alph*)]
\item If $p\ne0$, then $p\bmap r=0$. In (b) to (e), (g) and (h) let $p$ be prime.
\item For $m,s\in\N$ with $s+1<p^m$ and $t\in\Zm{p^m}$,
$\binom{\rep{t+1}}{s+1}\equiv\binom{\rep t}{s+1}+\binom{\rep t}{s}\pmod p$.
\item If $r_i<p^{e_i}$ for every $i$, then for every $\alpha\in\N^n$ we have
$\md\alpha\bres r=\bres{r-\alpha}$ and $\md\alpha\bmap r=\bmap{r-\alpha}$ if $\alpha\le r$, and
$\md\alpha\bres r=0$ and $\md\alpha\bmap r=0$ otherwise; moreover $\bmap r=\iotaN p\circ\bres r$,
$\md\alpha\bmap r(0)=\iotaN p(1)$ if $\alpha=r$ and $\md\alpha\bmap r(0)=0$ if $\alpha\ne r$, and
$\bmap r$ has degree at most $\abs r$.
\item $\bres s(0)=1$ if $s=0$ and $\bres s(0)=0$ otherwise, for every $s\in\N^n$; if $r\ne0$, then
$\bmap r(0)=0$; and if $r\in\Ie$, then $\bmap r\ne0$.
\item For $s\in\Ie$ and $c\colon\N^n\to\N$, respectively $c\colon\N^n\to\Z$,
$\md s\bigl(\sum_{r'\in\Ie}c_{r'}\bmap{r'}\bigr)(0)=\iotaN p(c_s\bmod p)$.
\item Let $N\ge1$ and $x\in\T$ with $Nx=0$. Then $x=\iotaN N(\mu)$ for some $\mu\in\Zm N$.
\item Let $g\colon G\to\T$ with $pg=0$ and $g(0)=0$. Then there is $c\colon\N^n\to\N$ with $c_{r'}<p$
for every $r'\in\N^n$ and $g=\sum_{r'\in\Ie}c_{r'}\bmap{r'}$.
\item Let $c,c'\colon\N^n\to\N$ with $c_{r'}<p$ and $c'_{r'}<p$ for every $r'\in\N^n$ and
$\sum_{r'\in\Ie}c_{r'}\bmap{r'}=\sum_{r'\in\Ie}c'_{r'}\bmap{r'}$. Then $c_{r'}=c'_{r'}$ for every
$r'\in\Ie$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The values of $\bmap r$ lie in $p^{-1}\Z/\Z$. (b) is the computation above. (c) Changing only
coordinate $i$, (b) gives $\bres r(x+\gen i)=\bres r(x)+\bres{r-1_i}(x)$ if $r_i>0$ and
$\bres r(x+\gen i)=\bres r(x)$ if $r_i=0$, that is, the case $\alpha=1_i$; induction on $\abs\alpha$
gives the formula for $\bres r$, and it passes to $\bmap r$ because $\iotaN p$ is additive. The value
at $0$ follows from (d), and the degree bound from \cref{lem:criterion}(a), since
$\abs\alpha=\abs r+1$ excludes $\alpha\le r$. (d) $\binom0{s_i}=0$ for $s_i>0$; and $\bmap r\ne0$ for
$r\in\Ie$ as $\md r\bmap r(0)=\iotaN p(1)\ne0$. (e) follows from (c), since $s$ is the only
$r'\in\Ie$ with $\md s\bmap{r'}(0)\ne0$. (f) If $t\in\R$ represents $x$, then $Nt=j\in\Z$ and
$x=\iotaN N(j\bmod N)$.

(g) For $s\in\N^n$, $p\,\md sg(0)=\md s(pg)(0)=0$, so $\md sg(0)=\iotaN p(\mu_s)$ with
$\mu_s\in\Zm p$ by (f). Put $c_s=\rep{\mu_s}$ for $s\in\Ie$, $c_s=0$ otherwise, and
$u=g-\sum_{r'\in\Ie}c_{r'}\bmap{r'}$. By (d) and (e), $\md su(0)=0$ for every $s$ with $s_i<p^{e_i}$
for all $i$. For $h\in G$ and $N\ge1$ with $Nh=0$, Newton's formula
$f(y+Nh)=\sum_{j=0}^N\binom Nj\fd h^jf(y)$ has left side $f(y)$, so
$\fd h^Nf=-\sum_{j=1}^{N-1}\binom Nj\fd h^jf$. If $\alpha_i\ge p^{e_i}$, apply this with $h=\gen i$,
$N=p^{e_i}$ and $f=\md\beta u$, where $\alpha=\beta+p^{e_i}1_i$: it writes $\md\alpha u(0)$ as a
$\Z$-combination of values $\md{\beta+j1_i}u(0)$ with $1\le j<p^{e_i}$ at indices of smaller total.
By induction on $\abs\alpha$, $\md\alpha u(0)=0$ for every $\alpha$, and $u=0$ by
\cref{lem:criterion}(b) with $j=0$.

(h) Apply $\md{r'}(\cdot)(0)$ to both sides; by (e), $\iotaN p(c_{r'}\bmod p)=\iotaN p(c'_{r'}\bmod p)$,
and as $\iotaN p$ is injective and $c_{r'},c'_{r'}<p$, $c_{r'}=c'_{r'}$.
\end{proof}

\subsection{The polynomial model}\label{sec:model}

In $\Z[X]$ the element $(1+X)^a$ plays the role of a point $a$ of $\Zm{p^m}$ and multiplication by
$X=(1+X)-1$ that of a difference. The wrap from $p^m-1$ to $0$ becomes the identity
$(1+X)\cdot(1+X)^{p^m-1}=1+\bigl((1+X)^{p^m}-1\bigr)$, invisible to every additive map that vanishes
on the multiples of $(1+X)^{p^m}-1$. Let $\ZX=\Z[X_0,\dots,X_{n-1}]$ and let $B$ be an abelian group.
For $x\in G$ and $\alpha\in\N^n$ put
\[
\gp x=\prod_i(1+X_i)^{\rep{x_i}},\qquad X^\alpha=\prod_iX_i^{\alpha_i},\qquad
\per i=(1+X_i)^{p^{e_i}}-1\quad(i<n).
\]
An additive map $\psi\colon\ZX\to B$ \emph{vanishes on period relations} if $\psi(g\per i)=0$ for
every $g\in\ZX$ and every $i<n$, and $\mapf\psi\colon G\to B$ is the map $\mapf\psi(x)=\psi(\gp x)$.

\begin{proposition}\label{prop:functional}
Let $p\ne0$, let $B$ be an abelian group and let $\psi\colon\ZX\to B$ be additive and vanish on
period relations.
\begin{enumerate}[label=(\alph*)]
\item For every $g\in\ZX$, $\alpha\in\N^n$ and $x\in G$, the map $f_g(y)=\psi(g\gp y)$ satisfies
$\md\alpha f_g(x)=\psi(gX^\alpha\gp x)$; in particular $\md\alpha\mapf\psi(x)=\psi(X^\alpha\gp x)$.
\item $\md\alpha\mapf\psi(0)=\psi(X^\alpha)$ for every $\alpha\in\N^n$.
\item Let $d\in\N$. If $\psi(X^\alpha)=0$ for every $\alpha$ with $\abs\alpha\ge d+1$, then
$\mapf\psi$ has degree at most $d$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix $i<n$ and $x\in G$. If $\rep{x_i}<p^{e_i}-1$, then $(1+X_i)\gp x=\gp{x+\gen i}$; otherwise
$(1+X_i)\gp x=\gp{x+\gen i}+c\,\per i$ with $c=\prod_{j\ne i}(1+X_j)^{\rep{x_j}}$. As $\psi$ vanishes
on period relations, in both cases
$\fd{\gen i}f_g(x)=\psi(g(1+X_i)\gp x)-\psi(g\gp x)=\psi(gX_i\gp x)$ for every $g$. For
$\abs\alpha=j+1$ write $\alpha=1_i+\beta$ with $\abs\beta=j$; then
$\md\alpha f_g=\fd{\gen i}\md\beta f_g$, and induction on $\abs\alpha$, with the case $1_i$ applied to
$gX^\beta$, gives the claim. (b) is (a) at $x=0$, as $\gp0=1$. (c) By (b) and
\cref{lem:criterion}(b), $\md\alpha\mapf\psi=0$ whenever $\abs\alpha=d+1$, and
\cref{lem:criterion}(a) applies.
\end{proof}

A root is thereby prescribed by values on monomials. For $r\in\Ie$ and $R\ge1$,
\cref{sec:lift,sec:steps,sec:maps,sec:lead} construct integers $\mv(\alpha)$, $\alpha\in\N^n$, that
vanish for $\abs\alpha>\rd Rr$, are congruent to $\pm\ind{\alpha=r}$ modulo $p$, and satisfy the period
condition that $p^R$ divides the value $\sum_{j<p^{e_i}}\binom{p^{e_i}}{j+1}\mv(\alpha+(j+1)1_i)$ on
$X^\alpha\per i$. The additive map $\psi$ with $\psi(X^\alpha)=\iotaN{p^R}(\mv(\alpha))$ then vanishes on
period relations, and $\mapf\psi$ is a root of $\pm\bmap r$ of degree at most $\rd Rr$
(\cref{prop:root-maps,cor:root-maps}).

\subsection{The universal property}

Let $A$ and $B$ be abelian groups. A map $f\colon A\to B$ extends to the additive map
$\rfun f\colon\Z[A]\to B$, $\rfun f\bigl(\sum_ac_a[a]\bigr)=\sum_ac_af(a)$, which takes the value
$\fd hf(x)$ on $[x]([h]-1)$; degree conditions on $f$ thus become vanishing conditions on powers of
the augmentation ideal $\Aug\subseteq\Z[A]$ of \cref{def:objects}. Let $\varepsilon\colon\Z[A]\to\Z$
be the ring map with $\varepsilon([a])=1$, so that $\Aug=\ker\varepsilon$, and for $y\in\Aug$ write
$y+\Aug^{k+1}$ for its class in $\Aug/\Aug^{k+1}$.

\begin{lemma}\label{lem:pairing}
Let $A$ and $B$ be abelian groups and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The map $f\mapsto\rfun f$ from $B^A$ to the additive maps $\Z[A]\to B$ is additive, and
$\rfun f(1)=f(0)$. For $x,h_1,\dots,h_m\in A$,
\[
\rfun f\bigl([x]([h_1]-1)\cdots([h_m]-1)\bigr)=\fd{h_1}\cdots\fd{h_m}f(x),
\]
and $([h_1]-1)\cdots([h_m]-1)\in\Aug^m$. The ideal $\Aug^m$ is contained in the ideal generated by
the products $([h_1]-1)\cdots([h_m]-1)$ with $h\in A^m$. If $f$ has degree at most $k$, then
$\rfun f(y)=0$ for every $y\in\Aug^{k+1}$.
\item If $f\colon A\to B$ has degree at most $k$, there is an additive map
$\qfun f\colon\Aug/\Aug^{k+1}\to B$ with $\qfun f(y+\Aug^{k+1})=\rfun f(y)$ for $y\in\Aug$; in
particular $\qfun f([x]-1+\Aug^{k+1})=f(x)-f(0)$ for $x\in A$.
\item Let $\chi\colon\Aug/\Aug^{k+1}\to B$ be additive and $\cmap\chi(x)=\chi([x]-1+\Aug^{k+1})$.
Then $\rfun{\cmap\chi}(y)=\chi\bigl(y-\varepsilon(y)+\Aug^{k+1}\bigr)$ for $y\in\Z[A]$, the map
$\cmap\chi$ has degree at most $k$, $\cmap\chi(0)=0$, and $\qfun{\cmap\chi}=\chi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Additivity of $f\mapsto\rfun f$ follows by evaluation on the basis elements $[a]$, and
$\rfun f(1)=\rfun f([0])=f(0)$. The product formula follows by induction on $m$ from
$[x]([h]-1)=[x+h]-[x]$, and the product lies in $\Aug^m$ as $\varepsilon([h]-1)=0$. For $m=0$ the
empty product is $1$. For $m=1$, the identity $y-\varepsilon(y)1=\sum_ac_a([a]-1)$ for
$y=\sum_ac_a[a]$ gives the assertion about generators, and taking powers gives the general case.
Finally the ideal generated by the $(k+1)$-fold products is spanned by the elements
$c[x]\prod_{j\le k}([h_j]-1)$, on which $\rfun f$ takes the value $c\,\fd{h_0}\cdots\fd{h_k}f(x)=0$.

(b) By (a), $\rfun f$ vanishes on $\Aug^{k+1}\cap\Aug$ and so factors through the quotient; and
$\rfun f([x]-1)=f(x)-f(0)$.

(c) The formula for $\rfun{\cmap\chi}$ holds at $y=c[x]$, and both sides are additive in $y$. For
$h\in A^{k+1}$ and $x\in A$ the element $y=[x]\prod_j([h_j]-1)$ lies in $\Aug^{k+1}$ by (a) and has
$\varepsilon(y)=0$, so $\fd{h_0}\cdots\fd{h_k}\cmap\chi(x)=\rfun{\cmap\chi}(y)=\chi(y+\Aug^{k+1})=0$.
Next $\cmap\chi(0)=\chi(0)=0$, and $\qfun{\cmap\chi}(y+\Aug^{k+1})=\rfun{\cmap\chi}(y)=\chi(y+\Aug^{k+1})$
for $y\in\Aug$, since $\varepsilon(y)=0$.
\end{proof}

\begin{corollary}\label{cor:duality}
Let $A$ and $B$ be abelian groups and $k\in\N$, and let $\Poly k^0(A,B)$ be the group of maps
$P\colon A\to B$ of degree at most $k$ with $P(0)=0$. There is an additive isomorphism
$\varphi\colon \Poly k^0(A,B)\to\operatorname{Hom}(\Aug/\Aug^{k+1},B)$ with
$\varphi(P)([x]-1+\Aug^{k+1})=P(x)$ for all $P\in \Poly k^0(A,B)$ and $x\in A$.
\end{corollary}

\begin{proof}
Put $\varphi(P)=\qfun P$ (\cref{lem:pairing}(b)); it is additive in $P$ since $\rfun P$ is
(\cref{lem:pairing}(a)), and $\varphi(P)([x]-1+\Aug^{k+1})=P(x)-P(0)=P(x)$. The map
$\chi\mapsto\cmap\chi$ lands in $\Poly k^0(A,B)$ and satisfies $\qfun{\cmap\chi}=\chi$ by
\cref{lem:pairing}(c), and $\cmap{(\qfun P)}(x)=\qfun P([x]-1+\Aug^{k+1})=P(x)$. So the two maps are
mutually inverse.
\end{proof}

%% file: sections/lift.tex

The integers $\mv(\alpha)$ of \cref{sec:model} are the constant terms obtained by applying three
operations to monomials (\cref{sec:steps,sec:maps}): interpolation on a set of nodes, a
substitution $\shift m$ and a lift $\Lift\ell s$. The period condition is proved by applying the
same operations to multiples of the period factor $(1+X)^{p^{e_i}}-1$: interpolation gives
divisibility by the block of shifted cyclotomic polynomials with indices in $(\ell,\ell+s]$ for any
$\ell+s\le e_i$, a substitution moves a block up, a lift lengthens it by one, and a block of length
$C$ forces the factor $p^C$ in the constant term (\cref{sec:cyclotomic}(c)). We also compute, for
each operation, the residue of the constant term modulo $p$ and the change in $X$-adic order.

\subsection{Cyclotomic products and shifts}\label{sec:cyclotomic}

Throughout, $X$ is one variable, $\cf Fk$ is the coefficient of $X^k$ in $F$, and $V(z)$ is the
value of $V\in\Z[X]$ at $z\in\C$. For $N\in\N$ let $\Phi_N\in\Z[X]$ be the $N$-th cyclotomic
polynomial, with $\Phi_0=1$. For $p\ge1$ and $j\in\N$ put $\zeta_j=\exp(2\pi\mathrm i/p^j)\in\C$, and
for $j,\ell,C,m,a\in\N$ put
\[
\Phit j=\Phi_{p^j}(X+1),\quad \cprod\ell C=\prod_{\ell<j\le\ell+C}\Phit j,\quad
\shift m(V)=V\bigl((X+1)^{p^m}-1\bigr),\quad
\bq a=\sum_{i<a}\tbinom a{i+1}X^i .
\]
For $\ell,C,j,m,a,\lambda\in\N$ and $V,V'\in\Z[X]$ we use the following facts.
\begin{enumerate}[label=(\alph*)]
\item Let $p\ne0$. Then $\zeta_j$ is a primitive $p^j$-th root of unity. If $\mu\in\C$ is a primitive
$p^j$-th root of unity, then $\Phit j(\mu-1)=0$, and $\mu^{p^m}$ is a primitive $p^{j-m}$-th root of
unity whenever $m\le j$. If $\cprod\ell C\mid V$, then $V(\mu-1)=0$ for every $j$ with
$\ell<j\le\ell+C$ and every primitive $p^j$-th root of unity $\mu$. If $p$ is prime, then
$\cprod\ell C\mid V$ if and only if $V(\zeta_j-1)=0$ for every $j$ with $\ell<j\le\ell+C$.
\item Let $p$ be prime. If $j>0$, then $\zeta_j\ne1$. If $\cprod\ell C\mid X^mV$, then
$\cprod\ell C\mid V$.
\item Let $p$ be prime. Then $\Phit j(0)=p$ for $j>0$, $\cprod\ell C(0)=p^C$, and if
$\cprod\ell C\mid V$, then $p^C\mid V(0)$.
\item The polynomials $\Phit j$ and $\cprod\ell C$ are monic; $\shift m(V+V')=\shift mV+\shift mV'$,
$\shift m(VV')=\shift mV\,\shift mV'$, $(\shift mV)(0)=V(0)$ and $(\shift mV)(z)=V((z+1)^{p^m}-1)$
for $z\in\C$. If $p$ is prime and $\cprod\ell C\mid V$, then $\cprod{\ell+m}C\mid\shift mV$.
\item $X\bq a=(X+1)^a-1$, $\bq a(0)=a$ and $\shift m(X^\lambda V)=X^\lambda\bq{p^m}^\lambda\shift m(V)$.
If $X^\lambda\mid V$, then $X^\lambda\mid\shift mV$ and $\cf{\shift mV}\lambda=p^{m\lambda}\cf V\lambda$.
\end{enumerate}
Only the converse in (a) needs an argument beyond the definitions: $\Phi_{p^j}$ is the minimal
polynomial of $\zeta_j$ over $\Q$ and $\Z$ is integrally closed, so each $\Phi_{p^j}$ with
$\ell<j\le\ell+C$ divides $V(X-1)$ in $\Z[X]$; for $p$ prime they are pairwise coprime in $\Q[X]$, so
their monic product divides $V(X-1)$ in $\Q[X]$ and hence in $\Z[X]$. Then (b) follows from (a) as
$\zeta_j-1\ne0$, (c) from $\Phi_{p^j}(1)=p$ for $j>0$, the last claim of (d) from (a) as
$\zeta_j^{p^m}$ is primitive of order $p^{j-m}$, and (e) from the binomial theorem and the
substitution $(X+1)^{p^m}-1=X\bq{p^m}$.

\subsection{Interpolation on the ordinary nodes}\label{sec:lift-nodes}

Under $X\mapsto\zeta-1$, with $\zeta$ of order $p^j>1$, the node $\bq a$ becomes
$(\zeta^a-1)/(\zeta-1)$ (\cref{sec:cyclotomic}(e)), and reducing $Y^m$ modulo a polynomial with the
roots $\bq a$, $a<p^{\ell+1}$, keeps its values at these nodes, at which $(XY+1)^{p^e}-1$ takes the value $\zeta^{ap^e}-1$,
which is $0$ when $j\le e$. In the ring
$\Z[X][Y]$ of polynomials in $Y$ over $\Z[X]$ let
\[
\nodep\ell(Y)=\prod_{a<p^{\ell+1}}(Y-\bq a),
\]
and let $\rc\ell rm\in\Z[X]$ be the coefficient of $Y^r$ in the remainder of $Y^m$ on division by the
monic polynomial $\nodep\ell$. Put $\rmon\ell rm=0$ if $m<r$ and $\rmon\ell rm=X^{m-r}\rc\ell rm$
otherwise, and let $\rmap\ell r\colon\Z[X]\to\Z[X]$ be the additive map with
$\rmap\ell r(cX^m)=c\,\rmon\ell rm$ for $c\in\Z$. For $B\in\Z[X]$ write $B(XY)\in\Z[X][Y]$ for the
image of $B$ under the ring map $X\mapsto XY$.

\begin{proposition}\label{prop:interpolation}
Let $\ell,r,m,s,e\in\N$ and $B\in\Z[X]$.
\begin{enumerate}[label=(\alph*)]
\item $\nodep\ell$ is monic of degree $p^{\ell+1}$ in $Y$. If $m<p^{\ell+1}$, then
$\rc\ell rm=\ind{r=m}$ and $\rmon\ell rm=\ind{m=r}$.
\item If $r<p^{\ell+1}$, then $X^r\rmap\ell r(B)$ is the coefficient of $Y^r$ in the remainder of
$B(XY)$ on division by $\nodep\ell$, and $\rmon\ell rm(0)=\ind{m=r}$.
\item $X^{m\tm r}\mid\rmon\ell rm$, and if $r\le m$, then $\cf{\rmon\ell rm}{m-r}=\rc\ell rm(0)$.
\item If $p$ is prime, $r<p^{\ell+1}$ and $\ell+s\le e$, then
$\cprod\ell s\mid\rmap\ell r\bigl(B\cdot((X+1)^{p^e}-1)\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) to (c) follow from the definitions: $\nodep\ell$ is a product of $p^{\ell+1}$ monic linear factors,
$Y^m$ is its own remainder if $m<p^{\ell+1}$, and for $B=cX^m$ the remainder of $B(XY)=cX^mY^m$ is
$cX^m$ times that of $Y^m$, while both sides of (b) are additive in $B$.

(d) By \cref{sec:cyclotomic}(a) it suffices to fix $j$ with $\ell<j\le\ell+s$ and to show that the
ring map $\psi\colon\Z[X]\to\C$, $X\mapsto\zeta-1$, where $\zeta=\zeta_j$, kills
$\rmap\ell r(F)$ for $F=B\cdot((X+1)^{p^e}-1)$. Applying $\psi$ to $X\bq a=(X+1)^a-1$ gives
$(\zeta-1)\psi(\bq a)=\zeta^a-1$. For $a,b<p^{\ell+1}\le p^j$, $\psi(\bq a)=\psi(\bq b)$ therefore
gives $\zeta^a=\zeta^b$ and $a=b$, as $\zeta$ is primitive of order $p^j$: the nodes $\psi(\bq a)$ are
distinct. Let $\widetilde F=F(XY)$ and let $\widetilde F^\psi,\nodep\ell^\psi\in\C[Y]$ be obtained by
applying $\psi$ to the coefficients. For $z\in\C$, $\widetilde F^\psi(z)$ is the value of $F$ at
$(\zeta-1)z$; at $z=\psi(\bq a)$ this is
$F(\zeta^a-1)=B(\zeta^a-1)\bigl((\zeta^a)^{p^e}-1\bigr)=0$, because $\zeta^{p^e}=1$, as $j\le e$. So
$\widetilde F^\psi$ vanishes at the $p^{\ell+1}$ distinct roots of $\nodep\ell^\psi$, and
$\nodep\ell^\psi\mid\widetilde F^\psi$. Since $\nodep\ell$ is monic, the image under $\psi$ of the
remainder of $\widetilde F$ modulo $\nodep\ell$ is the remainder of $\widetilde F^\psi$ modulo
$\nodep\ell^\psi$, which is $0$. By (b), $(\zeta-1)^r\psi(\rmap\ell r(F))=0$, and $\zeta-1\ne0$ by
\cref{sec:cyclotomic}(b) because $j>0$.
\end{proof}

At $X=0$ the node $\bq a$ becomes the integer $a$ (\cref{sec:cyclotomic}(e)), and modulo $p$ these
integers repeat with period $p$. The constant terms $\rc\ell rm(0)$, which give the residues modulo
$p$ of the values constructed later, are therefore computed in $\F_p[Y]$. For $p,q,a\in\N$ put
\[
\red_q(a)=a\quad\text{if }a<pq,\qquad \red_q(a)=q+\bigl((a\tm q)\bmod((p\tm1)q)\bigr)\quad\text{if }a\ge pq,
\]
where $x\bmod0=x$; the dependence on $p$ is not shown.

\begin{lemma}\label{lem:remainder-mod-p}
Let $q,a,\ell,r,m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $a<pq$, then $\red_q(a)=a$. If $p\ge2$ and $q>0$, then $\red_q(a)<pq$, and
$\red_q(a-(p-1)q)=\red_q(a)$ whenever $pq\le a$.
\item Let $p$ be prime and let $\pi\colon\Z[X]\to\F_p$ be the ring map $F\mapsto F(0)\bmod p$, applied
to coefficients on $\Z[X][Y]$. Then $\prod_{a<pq}(Y-a)=(Y^p-Y)^q$ in $\F_p[Y]$,
$\pi(\nodep\ell)=Y^{p^{\ell+1}}-Y^{p^\ell}$, the remainder of $Y^m$ on division by
$Y^{p^{\ell+1}}-Y^{p^\ell}$ in $\F_p[Y]$ is $Y^{\red_{p^\ell}(m)}$, and
$\rc\ell rm(0)\equiv\ind{\red_{p^\ell}(m)=r}\pmod p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is the definition. For $a\ge pq$, $\red_q(a)<q+(p-1)q=pq$. Since
$a-q=(a-(p-1)q-q)+(p-1)q$, the residues of $a-q$ and $a-(p-1)q-q$ modulo $(p-1)q$ agree; this is the
claim if $a-(p-1)q\ge pq$, and otherwise $0\le a-(p-1)q-q<(p-1)q$ and both sides equal $a-(p-1)q$.
(b) In $\F_p[Y]$ the coprime factors $Y-a$, $a<p$, divide $Y^p-Y$ by Fermat's theorem, and both sides
are monic of degree $p$; induction on $q$ gives the first identity, as the residues of the integers in
$[pq,pq+p)$ are those of $[0,p)$. As $\pi(\bq a)=a$, the case $q=p^\ell$ and the Frobenius identity
$(Y^p-Y)^{p^\ell}=Y^{p^{\ell+1}}-Y^{p^\ell}$ give $\pi(\nodep\ell)$. The remainder of $Y^m$ follows by
strong induction on $m$: for $m<p^{\ell+1}$ it is $Y^m$, and otherwise
$Y^m-Y^{m-(p-1)p^\ell}=Y^{m-p^{\ell+1}}(Y^{p^{\ell+1}}-Y^{p^\ell})$ and (a) applies. Division by a
monic polynomial commutes with $\pi$, which gives the last claim.
\end{proof}

\subsection{Unit nodes and the lift}\label{sec:lift-map}

For the discussion of the lift suppose $p$ is prime. A block $\cprod\ell s$ yields only $p^s$ in the
constant term. The lift $\Lift\ell s$ below gains one factor $\Phit{\ell+s+1}$ at the cost of
lowering the $X$-adic order by at most $\wt\ell=(p-1)p^\ell$. It uses a second interpolation, on the
nodes $\bq{pu}$ with $p\nmid u$, and the two sets of nodes have different roles. The ordinary nodes
$\bq a$, $a<p^{\ell+1}$, stay distinct at every root $\zeta_j-1$ with $j>\ell$, so their reduction
of a multiple of $(X+1)^{p^e}-1$ is divisible by the block $\cprod\ell s$ whenever $\ell+s\le e$ (\cref{prop:interpolation}(d)), and at $X=0$ they become the
integers $a$, which carry the residues modulo $p$ (\cref{lem:remainder-mod-p}). At the roots used
below, indexed by $a\ge\ell+2$, the unit nodes specialise to $(\zeta_a^{pu}-1)/(\zeta_a-1)$, and each
$\zeta_a^{pu}$ is a primitive root of unity of order $p^{a-1}$, so that their reduction sees the block
of its input moved up by one index; at $X=0$ every unit node becomes $pu\equiv0\pmod p$, so that
modulo $p$ this reduction is governed by $Y^{\wt\ell}$ rather than by $Y^{p^{\ell+1}}-Y^{p^\ell}$. Let
\[
\lunits\ell=\{u\in\N:1\le u\le p^{\ell+1},\ p\nmid u\},\qquad
\lnode\ell(Y)=\prod_{u\in\lunits\ell}(Y-\bq{pu})\in\Z[X][Y],
\]
let $\lres_\ell(m)\in\Z[X]$ be the value at $Y=1$ of the remainder of $Y^m$ on division by the
monic polynomial $\lnode\ell$, and let $\lred_\ell\colon\Z[X]\to\Z[X]$ be the additive map with
$\lred_\ell(cX^m)=cX^m\lres_\ell(m)$ for $c\in\Z$. For all $\ell,s,m\in\N$ and $f\in\Z[X]$:
\begin{enumerate}[label=(\roman*)]
\item $\card{\lunits\ell}=\wt\ell$, and $\lnode\ell$ is monic of degree $\wt\ell$ in $Y$;
\item $\lres_\ell(m)=1$ if $m<\wt\ell$;
\item $\lred_\ell(f)$ is the value at $Y=1$ of the remainder of $f(XY)$ on division by $\lnode\ell$;
\item $X^{\wt\ell}\mid f-\lred_\ell(f)$;
\item if $\cprod\ell s\mid f$, then $\cprod{\ell+1}s\mid\lred_\ell(f)$.
\end{enumerate}
For (i), exactly $p^\ell$ of the integers $1,\dots,p^{\ell+1}$ are divisible by $p$. For (ii), $Y^m$
is then its own remainder. (iii) holds as \cref{prop:interpolation}(b): both sides are additive, and
for $f=cX^m$ the remainder of $cX^mY^m$ is $cX^m$ times that of $Y^m$. For (iv) take $f=cX^m$; then
$f-\lred_\ell(f)=cX^m(1-\lres_\ell(m))$ is $0$ if $m<\wt\ell$ by (ii), and divisible by $X^m$, hence
by $X^{\wt\ell}$, otherwise. For (v), by \cref{sec:cyclotomic}(a) we fix $a$ with
$\ell+2\le a\le\ell+1+s$, put $\zeta=\zeta_a$ and $\psi\colon\Z[X]\to\C$, $X\mapsto\zeta-1$, and show
$\psi(\lred_\ell(f))=0$. Each $u\in\lunits\ell$ satisfies $u<p^{a-1}$, as $u\le p^{\ell+1}\le p^{a-1}$
and $u\ne p^{\ell+1}$, and $\zeta^{pu}$ is a primitive $p^{a-1}$-th root of unity because $u$ is
prime to $p$. As in the proof of \cref{prop:interpolation}(d), $(\zeta-1)\psi(\bq{pu})=\zeta^{pu}-1$,
so the nodes $\psi(\bq{pu})$ are distinct, and $\widetilde F=f(XY)$ satisfies
$\widetilde F^\psi(\psi(\bq{pu}))=f(\zeta^{pu}-1)=0$ by \cref{sec:cyclotomic}(a), since
$\ell<a-1\le\ell+s$. Hence $\lnode\ell^\psi\mid\widetilde F^\psi$, the image under $\psi$ of the
remainder of $\widetilde F$ modulo $\lnode\ell$ is $0$, and so is its value at $Y=1$, which is
$\psi(\lred_\ell(f))$ by (iii).

The lift numerator $\lnum\ell s(B)$ below is the difference of two summands. If $\cprod\ell s\mid B$,
the first vanishes at $\zeta_j-1$ for $\ell<j\le\ell+s$ through $B$ and for $j=\ell+s+1$ through its
factor $\Phit{\ell+s+1}$; the second vanishes for $j=\ell+1$ through its factor $\Phit{\ell+1}$ and
for $\ell+2\le j\le\ell+s+1$ through $\lred_\ell(B)$, by (v). So the difference is divisible by
$\cprod\ell{s+1}$. The factors $\lowf\ell$ and $\upf\ell s$ make it divisible by $X^{\wt\ell}$ as
well: $\Phit{\ell+1}$ and $\Phit{\ell+s+1}$ are Eisenstein at $p$ of degrees $\wt\ell$ and
$(p-1)p^{\ell+s}\ge\wt\ell$, so their coefficients below $X^{\wt\ell}$ are divisible by $p$, and dividing these
low parts by $p$ gives two factors whose combination cancels below $X^{\wt\ell}$, while $B$ and
$\lred_\ell(B)$ agree there by (iv). For $p\ge1$, $w\in\N$ and $F\in\Z[X]$ let
\[
\trunc_w(F)=\sum_{k<w}\cf FkX^k,\qquad \truncq_w(F)=\sum_{k<w}\fl{\cf Fk/p}X^k,
\]
put $\lowf\ell=\truncq_{\wt\ell}(\Phit{\ell+1})$ and $\upf\ell s=\truncq_{\wt\ell}(\Phit{\ell+s+1})$,
and for $B\in\Z[X]$ let
\[
\lnum\ell s(B)=\lowf\ell\Phit{\ell+s+1}B-\upf\ell s\Phit{\ell+1}\lred_\ell(B),
\]
and let $\Lift\ell s(B)$ be the quotient of $\lnum\ell s(B)$ on division by the monic polynomial
$X^{\wt\ell}$.

\begin{proposition}\label{prop:lift}
Let $p$ be prime, $\ell,s,j\in\N$ and $B,V,f\in\Z[X]$.
\begin{enumerate}[label=(\alph*)]
\item $\wt\ell>0$. If $j>0$, then $\Phit j$ has degree $(p-1)p^{j-1}$ and constant coefficient $p$,
and $p$ divides $\cf{\Phit j}k$ for every $k$ below the degree. Moreover
$p\lowf\ell=\trunc_{\wt\ell}(\Phit{\ell+1})$, $p\upf\ell s=\trunc_{\wt\ell}(\Phit{\ell+s+1})$ and
$\lowf\ell(0)=\upf\ell s(0)=1$.
\item $X^{\wt\ell}$ divides $\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}$ and $\lnum\ell s(B)$;
hence $X^{\wt\ell}\Lift\ell s(B)=\lnum\ell s(B)$, and $\Lift\ell s(B)=V$ whenever
$X^{\wt\ell}V=\lnum\ell s(B)$. The map $\Lift\ell s$ is additive and $\Lift\ell s(0)=0$.
\item If $\cprod\ell s\mid f$, then $\cprod\ell{s+1}\mid\Lift\ell s(f)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\wt\ell>0$ as $p\ge2$. For $j>0$ the polynomial $\Phit j$ has the degree $(p-1)p^{j-1}$ of
$\Phi_{p^j}$, it is Eisenstein at $p$ (the Mathlib theorem
\texttt{cyclotomic\_prime\_pow\_comp\_X\_add\_one\_isEisensteinAt}), and $\Phit j(0)=p$ by
\cref{sec:cyclotomic}(c). As $\wt\ell\le(p-1)p^{\ell+s}$, the degree of $\Phit{\ell+s+1}$, every
coefficient $\cf{\Phit{\ell+s+1}}k$ with $k<\wt\ell$ is divisible by $p$, and then
$p\fl{\cf{\Phit{\ell+s+1}}k/p}=\cf{\Phit{\ell+s+1}}k$, which gives the two identities (the first is
the case $s=0$). Finally $\truncq_w(F)(0)=\fl{\cf F0/p}=1$ when $w>0$ and $\cf F0=p$.

(b) Since $X^w\mid F-\trunc_w(F)$ for all $w$ and $F$, (a) gives
$\Phit{\ell+s+1}=p\upf\ell s+X^{\wt\ell}G_+$ and $\Phit{\ell+1}=p\lowf\ell+X^{\wt\ell}G_-$ with
$G_\pm\in\Z[X]$. Hence
$\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}=X^{\wt\ell}(\lowf\ell G_+-\upf\ell sG_-)$, and
\[
\lnum\ell s(B)=\lowf\ell\Phit{\ell+s+1}\bigl(B-\lred_\ell(B)\bigr)
+\bigl(\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}\bigr)\lred_\ell(B)
\]
is divisible by $X^{\wt\ell}$ by (iv). So $X^{\wt\ell}\Lift\ell s(B)=\lnum\ell s(B)$, and
$X^{\wt\ell}$ can be cancelled in the domain $\Z[X]$. As $\lred_\ell$ is additive, so is
$\lnum\ell s$, and the cancellation gives the additivity of $\Lift\ell s$ and $\Lift\ell s(0)=0$.

(c) By \cref{sec:cyclotomic}(b) it suffices to show
$\cprod\ell{s+1}\mid X^{\wt\ell}\Lift\ell s(f)=\lnum\ell s(f)$, and by \cref{sec:cyclotomic}(a) that
both summands of $\lnum\ell s(f)$ vanish at $\zeta_j-1$ for $\ell+1\le j\le\ell+s+1$, which is the
argument given before the definition of $\lnum\ell s$.
\end{proof}

The lift lowers the $X$-adic order by at most $\wt\ell$. When the order is at least $\wt\ell$ it
multiplies the lowest coefficient by $p$ times an integer congruent to $1$ modulo $p$, and
independently it changes the sign of the constant term modulo $p$ when $s\ge1$; \cref{sec:steps}
iterates both effects. For $m\in\N$ put
\[
\lfac_{\ell,s}(m)=\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}\lres_\ell(m).
\]

\begin{lemma}\label{lem:lift-coefficients}
Let $p$ be prime, $\ell,s,m,\lambda\in\N$ and $V,B\in\Z[X]$.
\begin{enumerate}[label=(\alph*)]
\item If $\wt\ell\le m$, then $\Lift\ell s(X^m)=X^{m-\wt\ell}\lfac_{\ell,s}(m)$; if $m<\wt\ell$,
then $X^m\mid\Lift\ell s(X^m)$. Further $\lfac_{\ell,s}(m)(0)=p\bigl(1-\lres_\ell(m)(0)\bigr)$, and
$p\mid\lres_\ell(m)(0)$ if $\wt\ell\le m$. If $X^\lambda\mid V$, then
$X^{\lambda\tm\wt\ell}\mid\Lift\ell s(V)$, and if moreover $\wt\ell\le\lambda$, then
\[
\cf{\Lift\ell s(V)}{\lambda-\wt\ell}=\cf V\lambda\cdot\lfac_{\ell,s}(\lambda)(0).
\]
\item If $s\ge1$, then $\Lift\ell s(B)(0)\equiv-B(0)\pmod p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $w=\wt\ell$. If $w\le m$, then
$\lnum\ell s(X^m)=\lowf\ell\Phit{\ell+s+1}X^m-\upf\ell s\Phit{\ell+1}X^m\lres_\ell(m)
=X^w\cdot X^{m-w}\lfac_{\ell,s}(m)$, and the uniqueness in \cref{prop:lift}(b) gives the formula. If
$m<w$, then $\lres_\ell(m)=1$ by (ii) of \cref{sec:lift-map}, so
$\lnum\ell s(X^m)=X^m(\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1})=X^w\cdot X^mK$, where
$X^wK=\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}$ by \cref{prop:lift}(b), and
$\Lift\ell s(X^m)=X^mK$. In both cases $X^{k\tm w}\mid\Lift\ell s(X^k)$ for every $k\in\N$. The value
$\lfac_{\ell,s}(m)(0)=p-p\lres_\ell(m)(0)$ follows from $\lowf\ell(0)=\upf\ell s(0)=1$ and
$\Phit{\ell+1}(0)=\Phit{\ell+s+1}(0)=p$ (\cref{prop:lift}(a)).

For the divisibility of $\lres_\ell(m)(0)$ let $\pi$ be as in \cref{lem:remainder-mod-p}(b). Since
$\pi(\bq{pu})=pu=0$ in $\F_p$, $\pi(\lnode\ell)=Y^{\card{\lunits\ell}}=Y^w$. If $w\le m$, then
$Y^w\mid Y^m$, so the remainder of $Y^m$ modulo $Y^w$ is $0$; as division by a monic polynomial and
evaluation at $Y=1$ commute with $\pi$, $\pi(\lres_\ell(m))=0$, that is, $p\mid\lres_\ell(m)(0)$.

Now let $X^\lambda\mid V$. Then $\cf Vk=0$ for $k<\lambda$, and by additivity
$\Lift\ell s(V)=\sum_{k\ge\lambda}\cf Vk\Lift\ell s(X^k)$. Each term is divisible by
$X^{k\tm w}$, hence by $X^{\lambda\tm w}$. If $w\le\lambda$, then $\lambda-w<k-w$ for $k>\lambda$,
so only $k=\lambda$ contributes to the coefficient of $X^{\lambda-w}$, and it contributes
$\cf V\lambda\cf{X^{\lambda-w}\lfac_{\ell,s}(\lambda)}{\lambda-w}=\cf V\lambda\lfac_{\ell,s}(\lambda)(0)$.

(b) Reduce coefficients modulo $p$, written $F\mapsto\bar F\in\F_p[X]$. By \cref{prop:lift}(a) and
\cref{sec:cyclotomic}(d), $\overline{\Phit j}=X^{(p-1)p^{j-1}}$ for $j>0$. As $\lred_\ell(1)=1$ by
(ii) of \cref{sec:lift-map}, \cref{prop:lift}(b) gives
$X^w\Lift\ell s(1)=\lowf\ell\Phit{\ell+s+1}-\upf\ell s\Phit{\ell+1}$, hence
$X^w\overline{\Lift\ell s(1)}=X^w\bigl(\overline{\lowf\ell}X^d-\overline{\upf\ell s}\bigr)$ with
$d=(p-1)p^{\ell+s}-w>0$, because $s\ge1$. Cancelling $X^w$ and evaluating at $0$ gives
$\Lift\ell s(1)(0)\equiv-\upf\ell s(0)=-1$. For $m>0$ both $X^m(0)$ and $\Lift\ell s(X^m)(0)$ vanish
modulo $p$: by (a), through the factor $X^m$ if $m<w$, the factor $X^{m-w}$ if $m>w$, and the value
$\lfac_{\ell,s}(w)(0)\in p\Z$ if $m=w$. The claim follows for every $B$ by additivity.
\end{proof}

%% file: sections/steps.tex

The maps of \cref{sec:maps} evaluate a monomial by a chain of operations in $\Z[X]$ at a sequence of
digits: shifts $\shift m$, multiplications by remainder polynomials and lifts $\Lift\ell s$. This
section follows divisibility by cyclotomic products, divisibility by powers of $X$ and the coefficient
at the lowest such power through a chain, and computes the constant term at the end modulo $p^{h+1}$,
$h$ the number of lifts. Consider a polynomial divisible by $X^\lambda$ with coefficient $c$ at
$X^\lambda$, at a digit $d$, and a step to a digit $d'\ge d$. The shift $\shift{d'-d}$ keeps the
divisibility by $X^\lambda$ and replaces $c$ by $p^{(d'-d)\lambda}c$ (\cref{sec:cyclotomic}(e)), and a
remainder polynomial divisible by $X^o$ with coefficient $\eta$ at $X^o$ gives divisibility by
$X^{\lambda+o}$ with coefficient $p^{(d'-d)\lambda}c\eta$. A lift at the digit $d'$ applied to a polynomial
divisible by $X^\mu$ gives one divisible by $X^{\mu\tm\wt{d'}}$; when $\mu\ge\wt{d'}$, the
coefficient at $X^{\mu-\wt{d'}}$ is the coefficient at $X^\mu$ times $p$ times an integer congruent
to $1$ modulo $p$ (\cref{lem:lift-coefficients}(a)). A positive power of $X$ carried to a later step at a larger digit is
turned by its shift into a further factor $p$. Under the hypotheses of \cref{prop:critical} the constant
term at the end is therefore congruent modulo $p^{h+1}$ to $p^h$ times the product of the coefficients
$\eta$ if every step consumes in lifts exactly the order its remainder creates and nothing is carried
in, and to $0$ otherwise.

Fix $p\in\N$. For $\ell,s,h\in\N$ let $\Liter\ell s0=\mathrm{id}$ and
$\Liter\ell s{h+1}=\Lift\ell{s+h}\circ\Liter\ell sh$. A \emph{step} $b$ consists of natural numbers
$d_b$ (its digit), $s_b$ (its start) and $h_b$ (its lift count) and a polynomial $\srem b\in\Z[X]$ (its
remainder). For a finite list $l$ of steps, $d\in\N$ and $F\in\Z[X]$ let $\apply([],d,F)=F$ and
\[
\apply(b{::}l,d,F)=\apply\bigl(l,d_b,\Liter{d_b}{s_b}{h_b}\bigl(\shift{d_b\tm d}(F)\,\srem b\bigr)\bigr).
\]
Let $\fe([],C)=C$ and $\fe(b{::}l,C)=\fe(l,C+h_b)$; $\tlc(l)=\sum_{b\in l}h_b$ and
$\tw(l)=\sum_{b\in l}h_b\wt{d_b}$, sums and products over a list running over its entries with
repetitions. By induction on $l$, $\fe(l,C)=C+\tlc(l)$.
The list $l$ is \emph{compatible} with $(d,C)$ if $l=[]$, or $l=b{::}l'$ with $d\le d_b$,
$s_b=C$ and $l'$ compatible with $(d_b,C+h_b)$. The digits of $l$ \emph{increase strictly from} $d$ if
$d<d_{b_1}<d_{b_2}<\dots$ for $l=[b_1,b_2,\dots]$, and they \emph{increase strictly} if $l=[]$ or
$l=b{::}l'$ and the digits of $l'$ increase strictly from $d_b$.

\begin{lemma}\label{lem:iterate}
Let $\ell,s,h,\lambda,d,C,k\in\N$, $V,V',F\in\Z[X]$, $z\in\Z$, let $l$ be a finite list of steps and $o$
a function from steps to $\N$. In \textup{(a)} to \textup{(h)} let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item $\Liter\ell sh(V+V')=\Liter\ell sh(V)+\Liter\ell sh(V')$ and $\Liter\ell sh(0)=0$.
\item If $\cprod\ell s\mid V$, then $\cprod\ell{s+h}\mid\Liter\ell sh(V)$.
\item If $X^\lambda\mid V$, then $X^{\lambda\tm h\wt\ell}\mid\Liter\ell sh(V)$.
\item If $h\wt\ell\le\lambda$ and $X^\lambda\mid V$, then there is $t\in\Z$ with
$\cf{\Liter\ell sh(V)}{\lambda-h\wt\ell}=\cf V\lambda\,p^h(1+pt)$.
\item If $s\ge1$, then $\Liter\ell sh(V)(0)\equiv(-1)^hV(0)\pmod p$.
\item If $l$ is compatible with $(d,C)$ and $\cprod dC\mid F$, then $p^{\fe(l,C)}\mid\apply(l,d,F)(0)$.
\item $\apply(l,d,V+V')=\apply(l,d,V)+\apply(l,d,V')$, $\apply(l,d,zV)=z\,\apply(l,d,V)$ and
$\apply(l,d,0)=0$.
\item If $X^{o(b)}\mid\srem b$ for all $b\in l$ and $X^\lambda\mid F$, then
$X^{(\lambda+\sum_{b\in l}o(b))\tm\tw(l)}\mid\apply(l,d,F)$.
\item Let $a,a'\in\N$ and $A,A'\in\Z[X]$ with $X^a\mid A$ and $X^{a'}\mid A'$. Then $X^{a+a'}\mid AA'$
and $\cf{AA'}{a+a'}=\cf Aa\cf{A'}{a'}$.
\item If $k\ge1$ and $X^k\mid V$, then $V(0)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) to (e) Induction on $h$, the case $h=0$ being trivial. Additivity and divisibility pass through one
lift by \cref{prop:lift}(b),(c), and additivity gives $\Liter\ell sh(0)=0$. For (c), one lift lowers the
exponent by at most $\wt\ell$ (\cref{lem:lift-coefficients}(a)), and
$(\lambda\tm h\wt\ell)\tm\wt\ell=\lambda\tm(h+1)\wt\ell$. For (d), if $(h+1)\wt\ell\le\lambda$, then
$m=\lambda-h\wt\ell\ge\wt\ell$, and \cref{lem:lift-coefficients}(a) multiplies the coefficient by
$p(1-\lres_\ell(m)(0))$ with $p\mid\lres_\ell(m)(0)$; a product of integers congruent to $1$ modulo
$p$ is congruent to $1$. For (e), each lift $\Lift\ell{s+h}$ changes the sign of the constant term
modulo $p$, as $s+h\ge1$ (\cref{lem:lift-coefficients}(b)). (i) Write $A=X^aB$ and $A'=X^{a'}B'$; then
$AA'=X^{a+a'}BB'$ and $\cf{AA'}{a+a'}=B(0)B'(0)$. (j) Evaluate $V=X^kU$, $U\in\Z[X]$, at $0$.

(f) to (h) Induction on $l$; for $l=[]$, (f) is \cref{sec:cyclotomic}(c) and (g), (h) are trivial. Let
$l=b{::}l'$. For (f), $d\le d_b$ and $s_b=C$, so $\cprod{d_b}C$ divides $\shift{d_b-d}(F)$ by
\cref{sec:cyclotomic}(d), hence $\shift{d_b-d}(F)\srem b$, and $\cprod{d_b}{C+h_b}$ divides the result
of the lifts by (b); as $l'$ is compatible with $(d_b,C+h_b)$ and $\fe(l,C)=\fe(l',C+h_b)$, the
induction hypothesis applies. For (g), $\shift{d_b\tm d}$ and the lifts are additive
(\cref{sec:cyclotomic}(d) and (a) of this lemma), and an additive map commutes with integer multiples and fixes $0$.
For (h), $X^\lambda\mid\shift{d_b\tm d}(F)$ by \cref{sec:cyclotomic}(e), so $X^{\lambda+o(b)}$ divides
$\shift{d_b\tm d}(F)\srem b$ by (i), and $X^{\lambda_1}$ with $\lambda_1=(\lambda+o(b))\tm h_b\wt{d_b}$
divides the result of the lifts by (c). The induction hypothesis gives the exponent
$(\lambda_1+\sum_{c\in l'}o(c))\tm\tw(l')$, which is at least $(\lambda+\sum_{c\in l}o(c))\tm\tw(l)$
because $\tw(l)=h_b\wt{d_b}+\tw(l')$.
\end{proof}

The first alternative of the hypothesis on the digits below allows a positive $\lambda$ and then forces
a strict first shift; the second allows a first shift by $0$ but requires $\lambda=0$.

\begin{proposition}\label{prop:critical}
Let $p$ be a prime, $o$ a function from steps to $\N$, $\eta$ a function from steps to $\Z$, $l$ a finite
list of steps and $d,\lambda\in\N$. Assume that $X^{o(b)}\mid\srem b$ and $\cf{\srem b}{o(b)}=\eta(b)$ for
all $b\in l$; that the digits of $l$ increase strictly from $d$, or $\lambda=0$ and the digits of $l$
increase strictly; and that $\lambda+\sum_{b\in l}o(b)=\tw(l)$. Then there is $t\in\Z$ with
\[
\apply(l,d,X^\lambda)(0)=\ind{\lambda=0\text{ and }o(b)=h_b\wt{d_b}\text{ for all }b\in l}\,
p^{\tlc(l)}\prod_{b\in l}\eta(b)+p^{\tlc(l)+1}t.
\]
\end{proposition}

\begin{proof}
We show the equivalent congruence modulo $p^{\tlc(l)+1}$, by induction on $l$, for all $d$ and
$\lambda$; let $\vartheta(l,\lambda)$ denote the indicator. If $l=[]$, the hypothesis reads
$\lambda=0$, and $\apply([],d,X^0)(0)=1=\vartheta([],0)$.

Let $l=b{::}l'$, write $h=h_b$, $w=\wt{d_b}$, $m=d_b\tm d$, $H=\tlc(l')$ and
$P=\prod_{c\in l'}\eta(c)$, so that $\tlc(l)=h+H$. The hypotheses on remainders hold for $l'$, and
under either alternative the digits of $l'$ increase strictly from $d_b$. By \cref{sec:cyclotomic}(e)
and \cref{lem:iterate}(i), $V=\shift m(X^\lambda)\srem b$ is divisible by $X^{\lambda+o(b)}$ with
coefficient $p^{m\lambda}\eta(b)$ there. Let $A=\Liter{d_b}{s_b}h(V)$, so that
$\apply(l,d,X^\lambda)=\apply(l',d_b,A)$.

Case $hw\le\lambda+o(b)$. Put $\lambda'=\lambda+o(b)-hw$. By \cref{lem:iterate}(c),(d), $X^{\lambda'}$
divides $A$ and $\kappa=\cf A{\lambda'}$ satisfies $\kappa\equiv p^{m\lambda+h}\eta(b)\pmod{p^{m\lambda+h+1}}$.
Then $X^{\lambda'+1}$ divides $A-\kappa X^{\lambda'}$, and since $\lambda'+\sum_{c\in l'}o(c)=\tw(l')$ by
the hypothesis on the sum, \cref{lem:iterate}(h),(j) give $\apply(l',d_b,A-\kappa X^{\lambda'})(0)=0$. By
\cref{lem:iterate}(g) and the induction hypothesis for $l'$, $d_b$, $\lambda'$ (first alternative),
\[
\apply(l,d,X^\lambda)(0)=\kappa\,\apply(l',d_b,X^{\lambda'})(0),\qquad
\apply(l',d_b,X^{\lambda'})(0)\equiv\vartheta(l',\lambda')\,p^HP\pmod{p^{H+1}}.
\]
If $\lambda=0$, then $\kappa\equiv p^h\eta(b)\pmod{p^{h+1}}$, and $\lambda'=0$ if and only if $o(b)=hw$, so
$\vartheta(l',\lambda')=\vartheta(l,0)$; as $p^h\mid\kappa$ and $p^H\mid\apply(l',d_b,X^{\lambda'})(0)$,
multiplying the two congruences gives
$\apply(l,d,X^0)(0)\equiv\vartheta(l,0)\,p^{h+H}\eta(b)P\pmod{p^{h+H+1}}$. If $\lambda>0$, then
$\vartheta(l,\lambda)=0$ and the second alternative is excluded, so $d<d_b$ and $m\lambda\ge1$: the
carried power $X^\lambda$ has produced the factor $p^{m\lambda}$, so $p^{h+1}\mid\kappa$, while
$p^H$ divides $\apply(l',d_b,X^{\lambda'})(0)$, and the value is divisible by $p^{h+H+1}$.

Case $hw>\lambda+o(b)$. As $X^0\mid A$, \cref{lem:iterate}(h) makes $\apply(l',d_b,A)$ divisible by
$X^{(\sum_{c\in l'}o(c))\tm\tw(l')}$, and $\sum_{c\in l'}o(c)-\tw(l')=hw-\lambda-o(b)\ge1$ by the
hypothesis on the sum, so the value is $0$ by \cref{lem:iterate}(j). The indicator is $0$ as well,
since $\lambda=0$ and $o(b)=hw$ would contradict $hw>\lambda+o(b)$.
\end{proof}

%% file: sections/maps.tex

By \cref{prop:functional}, an additive functional $\psi$ on $\ZX$ that vanishes on period relations
defines a map $\mapf\psi\colon G\to\T$ whose differences $\md\alpha\mapf\psi(0)$ are the values
$\psi(X^\alpha)$. This section assigns to each monomial an integer, its monomial value, computed by the
chain of operations of \cref{sec:steps}, and proves the properties of the resulting map
(\cref{prop:top-degree,prop:root-maps}). The data that make this map a root of $\pm\bmap r$ of degree
$\rd Rr$ are chosen in \cref{sec:lead}.

The monomial value of $X^\alpha$ is the constant term of a polynomial in one variable built digit by
digit: at digit $\ell$ the current polynomial is shifted, multiplied by the product of the remainder
monomials $\rmon\ell{r_i}{\alpha_i}$ over the coordinates $i$ assigned to $\ell$, and lifted a
prescribed number of times. Once the support condition is imposed, each supported coordinate enters
through its own remainder factor. A positive exponent in an unsupported coordinate makes the monomial
value zero. If only $\alpha_i$ changes for a supported coordinate $i$, every other factor, every shift,
every lift and every step at another digit stay fixed, and for $p$ prime the value is an additive
function of that one factor. The period condition for coordinate $i$, which concerns the indices
$\alpha+(j+1)1_i$ for $j<p^{e_i}$, therefore becomes a statement about the single polynomial
$\rmap\ell{r_i}\bigl(X^{\alpha_i}((X+1)^{p^{e_i}}-1)\bigr)$, which \cref{prop:interpolation}(d) controls.

A \emph{lift datum} $D$ consists of a digit bound $B\in\N$, start exponents $s\colon\N\to\N$, lift
counts $h\colon\N\to\N$ and digits $d_i\in\N$ for $i<n$. Fix $r\in\N^n$, let
$\supp r=\{i<n:r_i>0\}$ and, for $\ell\in\N$, let the \emph{fibre} be
$\fib\ell=\{i\in\supp r:d_i=\ell\}$. The datum $D$ is \emph{admissible} for $r$ if
$s_{\ell+1}=s_\ell+h_\ell$ for every $\ell$, $s_0\ge1$, and $d_i<B$, $r_i<p^{d_i+1}$ and
$d_i+s_{d_i}\le e_i$ for every $i\in\supp r$. For $\alpha\in\N^n$ and $\ell\in\N$ put
$\Pi_\ell(\alpha)=\prod_{i\in\fib\ell}\rmon\ell{r_i}{\alpha_i}$; the step $\ell$ of $\alpha$ is the
step with digit $\ell$, start $s_\ell$, lift count $h_\ell$ and remainder $\Pi_\ell(\alpha)$, and
$\mathrm{st}(\alpha)$ is the list of the steps $0,1,\dots,B-1$ of $\alpha$. The \emph{monomial value}
of $\alpha$ is
\[
\mv(\alpha)=\apply\bigl(\mathrm{st}(\alpha),0,1\bigr)(0)\in\Z\quad\text{if }\alpha_i=0\text{ whenever }r_i=0,
\qquad \mv(\alpha)=0\quad\text{otherwise}.
\]
Put $\totlift=\sum_{\ell<B}h_\ell$ and $\deg D=\abs r+\sum_{\ell<B}h_\ell\wt\ell$. The \emph{top index
set} $\Tset D$ is the set of $\alpha\in\N^n$ such that (i) $\alpha_i=0$ whenever $r_i=0$; (ii)
$\red_{p^{d_i}}(\alpha_i)=r_i$ whenever $r_i>0$; and (iii)
$\sum_{i\in\fib\ell}\alpha_i=\sum_{i\in\fib\ell}r_i+h_\ell\wt\ell$ for every $\ell<B$. For $p\ge1$ let
$\psi_D\colon\ZX\to\T$ be the additive map with $\psi_D(X^\alpha)=\iotaN{p^{s_B}}(\mv(\alpha)\bmod p^{s_B})$
for every $\alpha$ (the monomials form a basis of $\ZX$); the \emph{root map} of $D$ is
$\rootmap D\colon G\to\T$ (\cref{prop:functional}). These objects depend on $p$, $e$ and $r$, which
are fixed.

Let $D$ be admissible for $r$. By induction on $m$, for $q\le\ell$ the list of the steps
$\ell,\dots,\ell+m-1$ of $\alpha$ is compatible with $(q,s_\ell)$, with final exponent $s_{\ell+m}$, and
its digits increase strictly from every $q<\ell$; so the digits of $\mathrm{st}(\alpha)$ increase
strictly, $\tlc(\mathrm{st}(\alpha))=\totlift$ and $\tw(\mathrm{st}(\alpha))=\sum_{\ell<B}h_\ell\wt\ell$.
Also $s_m=s_0+\sum_{\ell<m}h_\ell$, so $s$ is nondecreasing and $s_B=s_0+\totlift$. Define $P_\ell$ by the
recurrence
\[
P_0=1,\qquad P_{\ell+1}=\Liter\ell{s_\ell}{h_\ell}\bigl(V_\ell\,\Pi_\ell(\alpha)\bigr),\qquad
V_0=P_0,\quad V_\ell=\shift1(P_\ell)\ (\ell\ge1),
\]
so that $P_\ell$ and $V_\ell$ depend on $\alpha$ only through the $\alpha_k$ with $d_k<\ell$. As the step
$\ell$ has digit $\ell$ and the step before it the digit $\ell-1$, unfolding the definition of $\apply$
along the steps $0,\dots,\ell$ gives, for $\ell<B$ and every $\alpha$ with $\alpha_k=0$ whenever
$r_k=0$, the tail formula
\[
\mv(\alpha)=\tau_\ell\bigl(\Pi_\ell(\alpha)\bigr),\qquad
\tau_\ell(\Theta)=\apply\bigl(\mathrm{st}_{>\ell}(\alpha),\ell,\Liter\ell{s_\ell}{h_\ell}(V_\ell\Theta)\bigr)(0),
\]
where $\mathrm{st}_{>\ell}(\alpha)$, the list of the steps $\ell+1,\dots,B-1$ of $\alpha$, depends on
$\alpha$ only through the $\alpha_k$ with $d_k>\ell$. For $p$ prime, $\tau_\ell\colon\Z[X]\to\Z$ is
additive by \cref{lem:iterate}(a),(g).

\begin{proposition}\label{prop:top-degree}
Let $r\in\N^n$ and let $D$ be a lift datum admissible for $r$. Every $\alpha\in\Tset D$ has
$\abs\alpha=\deg D$. If moreover $p$ is prime, then for every $\alpha\in\N^n$ with $\abs\alpha=\deg D$
there is $t\in\Z$ with
\[
\mv(\alpha)=p^{\totlift}\,\ind{\alpha\in\Tset D}+p^{\totlift+1}t.
\]
\end{proposition}

\begin{proof}
Let $\alpha\in\Tset D$. By (i), $\alpha$ vanishes off $\supp r$, and since $d_i<B$ for $i\in\supp r$ the
fibres $\fib\ell$, $\ell<B$, partition $\supp r$. Summing (iii) over $\ell<B$ gives
$\abs\alpha=\abs r+\sum_{\ell<B}h_\ell\wt\ell=\deg D$.

Now let $p$ be prime and $\abs\alpha=\deg D$. If $\alpha_k>0$ for some $k$ with $r_k=0$, then
$\mv(\alpha)=0$ and $\alpha\notin\Tset D$ by (i); take $t=0$. If $r_i>0$ and $\alpha_i<r_i$ for some
$i$, then $\rmon{d_i}{r_i}{\alpha_i}=0$ by definition, so $\mv(\alpha)=\tau_{d_i}(0)=0$ by the tail
formula; and $\alpha_i<r_i<p\cdot p^{d_i}$ gives $\red_{p^{d_i}}(\alpha_i)=\alpha_i\ne r_i$
(\cref{lem:remainder-mod-p}(a)), so $\alpha\notin\Tset D$ by (ii); take $t=0$. In the remaining case
$\alpha$ vanishes off $\supp r$ and $r_i\le\alpha_i$ for $i\in\supp r$. For the step $b$ of $\alpha$
with digit $\ell$ put $o(b)=\sum_{i\in\fib\ell}(\alpha_i-r_i)$ and
$\eta(b)=\prod_{i\in\fib\ell}\rc\ell{r_i}{\alpha_i}(0)$. By \cref{prop:interpolation}(c) each factor
$\rmon\ell{r_i}{\alpha_i}$ is divisible by $X^{\alpha_i-r_i}$ with coefficient $\rc\ell{r_i}{\alpha_i}(0)$
there, so by \cref{lem:iterate}(i), applied factor by factor, $X^{o(b)}\mid\srem b$ and
$\cf{\srem b}{o(b)}=\eta(b)$. Summing over the fibres,
$\sum_bo(b)=\abs\alpha-\abs r=\sum_{\ell<B}h_\ell\wt\ell=\tw(\mathrm{st}(\alpha))$. As the digits of
$\mathrm{st}(\alpha)$ increase strictly, \cref{prop:critical} applies to $\mathrm{st}(\alpha)$ with
initial digit $0$, $\lambda=0$ and its second alternative; with $\tlc(\mathrm{st}(\alpha))=\totlift$ it
gives $t'\in\Z$ with
\[
\mv(\alpha)=\ind{o(b)=h_\ell\wt\ell\text{ for the step $b$ with digit $\ell$, for every }\ell<B}\,
p^{\totlift}\prod_{i\in\supp r}\rc{d_i}{r_i}{\alpha_i}(0)+p^{\totlift+1}t'.
\]
Since $o(b)+\sum_{i\in\fib\ell}r_i=\sum_{i\in\fib\ell}\alpha_i$, the indicator is that of (iii). By
\cref{lem:remainder-mod-p}(b) the product equals $\ind{\red_{p^{d_i}}(\alpha_i)=r_i\text{ for all }
i\in\supp r}+pt''$ for some $t''\in\Z$, and this indicator is that of (ii), while (i) holds. If (iii)
fails, then $\alpha\notin\Tset D$ and $t=t'$; otherwise $t=t'+t''$.
\end{proof}

\begin{proposition}\label{prop:root-maps}
Let $p\ge1$, $r\in\N^n$ and let $D$ be a lift datum. Clause (d) needs no further hypothesis; in
clauses (a) to (c), (e) and (f) let $p$ be prime and $D$ admissible for $r$.
\begin{enumerate}[label=(\alph*)]
\item $\psi_D$ vanishes on period relations, and
$\md\alpha\rootmap D(0)=\iotaN{p^{s_B}}(\mv(\alpha)\bmod p^{s_B})$ for every $\alpha\in\N^n$.
\item $\rootmap D$ has degree at most $\deg D$.
\item If $r\ne0$, then $\rootmap D(0)=0$.
\item $p^{s_B}\rootmap D=0$.
\item If $r_i<p^{e_i}$ for every $i$, then $p^{s_B\tm1}\rootmap D=(-1)^{\totlift}\bmap r$.
\item If $\alpha\in\N^n$ and $\abs\alpha=\deg D$, then $p^{s_0}\md\alpha\rootmap D(0)=0$ and
$p^{s_0\tm1}\md\alpha\rootmap D(0)=\iotaN p(\ind{\alpha\in\Tset D})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\alpha\in\N^n$ and $i<n$. By the binomial theorem
$X^\alpha\per i=\sum_{j<p^{e_i}}\binom{p^{e_i}}{j+1}X^{\alpha+(j+1)1_i}$, so
$\psi_D(X^\alpha\per i)=\iotaN{p^{s_B}}(\Sigma\bmod p^{s_B})$ with
$\Sigma=\sum_{j<p^{e_i}}\binom{p^{e_i}}{j+1}\mv(\alpha+(j+1)1_i)$, and it suffices to show
$p^{s_B}\mid\Sigma$. If $\alpha_k>0$ for some $k$ with $r_k=0$, or if $r_i=0$, then every index
$\alpha+(j+1)1_i$ is positive at a coordinate where $r$ vanishes, and $\Sigma=0$. Otherwise let
$\ell=d_i$, so that $\ell<B$ and $i\in\fib\ell$. The indices $\alpha+(j+1)1_i$ agree with $\alpha$ off
the coordinate $i$, which has digit $\ell$; so $V_\ell$ and $\mathrm{st}_{>\ell}$ are those of $\alpha$,
and only the factor of $i$ in $\Pi_\ell$ changes. Let
$\Pi'=\prod_{k\in\fib\ell\setminus\{i\}}\rmon\ell{r_k}{\alpha_k}$. By the tail formula, the additivity of
$\tau_\ell$ and of $\rmap\ell{r_i}$, which sends $X^m$ to $\rmon\ell{r_i}m$, and
$X^{\alpha_i}\bigl((X+1)^{p^{e_i}}-1\bigr)=\sum_{j<p^{e_i}}\binom{p^{e_i}}{j+1}X^{\alpha_i+j+1}$,
\[
\Sigma=\tau_\ell(\Theta),\qquad \Theta=\rmap\ell{r_i}\bigl(X^{\alpha_i}((X+1)^{p^{e_i}}-1)\bigr)\,\Pi'.
\]
Admissibility gives $r_i<p^{\ell+1}$ and $\ell+s_\ell\le e_i$, so $\cprod\ell{s_\ell}\mid\Theta$ by
\cref{prop:interpolation}(d), and $\cprod\ell{s_{\ell+1}}$ divides
$\Liter\ell{s_\ell}{h_\ell}(V_\ell\Theta)$ by \cref{lem:iterate}(b). The list
$\mathrm{st}_{>\ell}(\alpha)$ is compatible with $(\ell,s_{\ell+1})$ with final exponent $s_B$, so
$p^{s_B}\mid\Sigma$ by \cref{lem:iterate}(f). The map $g\mapsto\psi_D(g\per i)$ is additive and $\ZX$ is
spanned by the integer multiples of monomials, so $\psi_D$ vanishes on period relations. The formula
for $\md\alpha\rootmap D(0)$ is \cref{prop:functional}(b).

(b) Let $\abs\alpha>\deg D$; we show $\mv(\alpha)=0$. If $\alpha_k>0$ for some $k$ with $r_k=0$, this is
the definition; if $r_i>0$ and $\alpha_i<r_i$ for some $i$, it was shown in the proof of
\cref{prop:top-degree}. Otherwise, with $o$ as there, $X^{o(b)}$ divides the remainder of every step
$b$, and \cref{lem:iterate}(h) with $\lambda=0$ shows that $\apply(\mathrm{st}(\alpha),0,1)$ is
divisible by $X^{\sum_bo(b)\tm\tw(\mathrm{st}(\alpha))}$. As $\sum_bo(b)+\abs r=\abs\alpha$, this exponent
is $\abs\alpha-\deg D\ge1$, and the constant term vanishes by \cref{lem:iterate}(j). Hence
$\psi_D(X^\alpha)=0$ whenever $\abs\alpha\ge\deg D+1$, and \cref{prop:functional}(c) applies.

(c) By (a) with $\alpha=0$, $\rootmap D(0)=\iotaN{p^{s_B}}(\mv(0)\bmod p^{s_B})$, and $\mv(0)=0$ as in
(b), since $0<r_i$ for some $i$.

(d) The values of $\psi_D$ on monomials are annihilated by $p^{s_B}$, so $p^{s_B}\psi_D=0$ by
additivity, and $\rootmap D(x)=\psi_D(\gp x)$.

(e) First, $\mv(\alpha)\equiv(-1)^{\totlift}\ind{\alpha=r}\pmod p$ for every $\alpha$. If $\alpha_k>0$
for some $k$ with $r_k=0$, both sides vanish. Otherwise follow the constant term along
$\mathrm{st}(\alpha)$ from $1$: a shift does not change it (\cref{sec:cyclotomic}(d)); the remainder of
the step $\ell$ multiplies it by $\Pi_\ell(\alpha)(0)=\prod_{i\in\fib\ell}\ind{\alpha_i=r_i}$
(\cref{prop:interpolation}(b), as $r_i<p^{\ell+1}$); and the $h_\ell$ lifts multiply it by
$(-1)^{h_\ell}$ modulo $p$ (\cref{lem:iterate}(e), as $s_\ell\ge s_0\ge1$). Hence
$\mv(\alpha)\equiv(-1)^{\totlift}\prod_{i\in\supp r}\ind{\alpha_i=r_i}\pmod p$, and the product is
$\ind{\alpha=r}$ since $\alpha$ vanishes off $\supp r$. By \cref{lem:criterion}(b)
with $j=0$ it suffices to compare $\md\alpha(\cdot)(0)$ of both sides for every $\alpha$. For $L\ge1$
and $y\in\Z$, $\iotaN{p^L}(p^{L-1}y\bmod p^L)=\iotaN p(y\bmod p)$, both being $y/p$ modulo $1$. As
$\md\alpha$ commutes with multiplication by integers and $s_B\ge1$, (a) gives
\[
p^{s_B-1}\md\alpha\rootmap D(0)=\iotaN{p^{s_B}}\bigl(p^{s_B-1}\mv(\alpha)\bmod p^{s_B}\bigr)
=\iotaN p\bigl(\mv(\alpha)\bmod p\bigr)=\iotaN p\bigl((-1)^{\totlift}\ind{\alpha=r}\bmod p\bigr),
\]
which is $(-1)^{\totlift}\md\alpha\bmap r(0)$ by \cref{prop:binomial}(c).

(f) By (a), \cref{prop:top-degree} and $s_B=s_0+\totlift$,
$\md\alpha\rootmap D(0)=\iotaN{p^{s_B}}(p^{\totlift}y\bmod p^{s_B})$ with
$y=\ind{\alpha\in\Tset D}+pt$. Hence $p^{s_0}\md\alpha\rootmap D(0)=0$, and as $s_0\ge1$ gives
$p^{s_0-1}p^{\totlift}=p^{s_B-1}$, the identity in (e) with $L=s_B$ gives
$p^{s_0-1}\md\alpha\rootmap D(0)=\iotaN p(y\bmod p)=\iotaN p(\ind{\alpha\in\Tset D})$.
\end{proof}

\Cref{cor:root-maps} applies \cref{prop:root-maps} to the lift datum of a pair $(r,R)$ chosen in
\cref{sec:lead}.

%% file: sections/lead.tex

For $r\in\Ie$ and $R\ge1$ this section chooses one lift datum $D_{r,R}$ whose degree is $\rd Rr$; by
\cref{prop:root-maps} it yields roots of $\pm\bmap r$ of that degree (\cref{cor:root-maps}). It then
attaches to $(r,R)$ a leading exponent in the top index set $\Tset{D_{r,R}}$ which, together with the
first layer used, determines $(r,R)$. This excludes cancellation among such roots in top degree and
gives the lower bound on the degrees of digit expansions (\cref{thm:no-cancellation}), which
\cref{sec:roots} uses for \cref{thm:least-degree}.

Let $r\in\N^n$ and $R\in\N$, and recall $a_i$, $\lw vr$, $\rd Rr$ and $E$ from \cref{sec:intro} and
the lift data of \cref{sec:maps}. Put
\[
\ilay rR=\min\bigl(\{R\}\cup\{e_i\tm a_i:r_i>0\}\bigr),\qquad
\act v=\{i:r_i>0,\ e_i\tm a_i\le v\},\qquad \mdig v=\max_{i\in\act v}a_i,
\]
with $\mdig v=0$ if $\act v=\emptyset$. For $\ell\in\N$ let
$h_\ell=\card{\{v:\ilay rR\le v<R,\ \mdig v=\ell\}}$ be the number of layers spent at digit $\ell$,
$s_\ell=\ilay rR+\sum_{j<\ell}h_j$, and let $d_i$ be the largest $\ell\le e_i$ with
$\ell+s_\ell\le e_i$, or $0$ if there is none. Then $D_{r,R}$ is the lift datum with digit bound $E$,
start exponents $s$, lift counts $h$ and digits $d$. The digit $d_i$ may differ from $a_i$. Call $i$ \emph{matched} if $r_i>0$ and $a_i=d_i$, and \emph{least of its digit}
if moreover no matched $j<i$ has $d_j=d_i$. The \emph{leading exponent} $\lead rR\in\N^n$ and the
weighted sum are
\[
\lead rR_i=r_i+\ind{i\text{ least of its digit}}\,h_{d_i}\wt{d_i},\qquad
\ws(\alpha)=\sum_{i<n}(n-i)\alpha_i .
\]
For $p\ne0$ let $\rootof rR=\rootmap{D_{r,R}}$ and $\sroot rR=(-1)^{R\tm\ilay rR}\rootof rR$. The
fibres $\fib\ell$, the degree, the total lift $\totlift$ and $\Tset{D_{r,R}}$ refer to $D_{r,R}$ and $r$.

\begin{proposition}\label{cor:root-maps}
Let $r\in\N^n$ and $R\in\N$. Then $s_0=\ilay rR$. If $r\in\Ie$, then $s_E=R$ and
$\totlift(D_{r,R})=R\tm\ilay rR$. If moreover $p$ is prime and $R\ge1$, then $D_{r,R}$ is admissible
for $r$ and its degree is $\rd Rr$. If $p\ne0$ and $r\in\Ie$, then $p^R\rootof rR=0$
and $p^m\sroot rR=0$ for every $m\ge R$. If moreover $p$ is prime and $R\ge1$, then, with $c=\ilay rR$,
$\rootof rR$ and $\sroot rR$ have degree at most $\rd Rr$ and vanish at $0$,
$p^{R-1}\rootof rR=(-1)^{R\tm c}\bmap r$, $p^{R-1}\sroot rR=\bmap r$, and for every $\alpha\in\N^n$
with $\abs\alpha=\rd Rr$,
\[
p^{c}\,\md\alpha\rootof rR(0)=0,\qquad
p^{c\tm1}\,\md\alpha\rootof rR(0)=\iotaN p\bigl(\ind{\alpha\in\Tset{D_{r,R}}}\bigr).
\]
\end{proposition}

\begin{proof}
Write $c=\ilay rR$; then $s_0=c$, $s_{\ell+1}=s_\ell+h_\ell$ and $c\le R$. By induction on $\ell$,
$s_\ell=c+\card{\{v\in[c,R):\mdig v<\ell\}}$. Let $r_i>0$. A layer $v\in[c,R)$ with $\mdig v<a_i$ has
$v<e_i\tm a_i$, since otherwise $i\in\act v$ and $a_i\le\mdig v$; as $c\le e_i\tm a_i$, the count gives
$s_{a_i}\le e_i\tm a_i$. Now let $r\in\Ie$. For $r_i>0$ we have $r_i<p^{e_i}$, hence $a_i<e_i$, so
$\ell=a_i$ satisfies $\ell+s_\ell\le e_i$; thus $a_i\le d_i$ and $d_i+s_{d_i}\le e_i$. As $r\ne0$,
$E>0$ and $\mdig v<E$ for every $v$. So $s_E=c+(R-c)=R$ and
$\totlift(D_{r,R})=\sum_{\ell<E}h_\ell=s_E-s_0=R-c$.

Now let $p$ be prime and $R\ge1$. Every candidate in the minimum defining $c$ is at least $1$, so
$s_\ell\ge s_0=c\ge1$. Hence $d_i<d_i+s_{d_i}\le e_i\le E$ and $r_i<p^{a_i+1}\le p^{d_i+1}$ whenever
$r_i>0$. These are the conditions of admissibility.

For the degree, grouping the layers by $\mdig v<E$ gives
$\sum_{\ell<E}h_\ell\wt\ell=\sum_{v\in[c,R)}\wt{\mdig v}$, while
$\rd Rr-\abs r=\sum_{1\le v<R}\lw vr$. For $v<c$ no $i$ with $r_i>0$ has $e_i\tm a_i\le v$, so
$\lw vr=0$. If $c<R$, the minimum $c$ is attained at some $i$ with $r_i>0$ and $e_i\tm a_i\le c$, so
$\act v\ne\emptyset$ for $v\ge c$; then the maximum of $(p-1)p^{a_i}$ over $i\in\act v$ is attained
where $a_i=\mdig v$, that is, $\lw vr=\wt{\mdig v}$. Splitting $[1,R)$ at $c$ gives the degree
$\abs r+\sum_{v\in[c,R)}\wt{\mdig v}=\rd Rr$.

For the maps, \cref{prop:root-maps}(d) with $s_E=R$ gives $p^R\rootof rR=0$, hence
$p^m\sroot rR=\pm p^{m-R}p^R\rootof rR=0$ for $m\ge R$. Under the further hypotheses $D_{r,R}$ is
admissible of degree $\rd Rr$ with $s_0=c$ and $\totlift=R\tm c$, and \cref{prop:root-maps}(b), (c),
(e), (f) give the assertions for $\rootof rR$. Multiplication by $(-1)^{R\tm c}$ preserves the degree
bound and vanishing at zero and changes the root identity to $p^{R-1}\sroot rR=\bmap r$. The displayed
top-difference identities are stated for $\rootof rR$.
\end{proof}

The leading exponent puts the excess of a digit on the least matched coordinate of that digit. The next
lemma shows that such a coordinate exists whenever its digit receives lifts, and pins down its
exponent $e_i$.

\begin{lemma}\label{lem:matched}
Let $r\in\Ie$, $R\in\N$ and $\ell\in\N$ with $h_\ell>0$.
\begin{enumerate}[label=(\alph*)]
\item Some $i$ has $r_i>0$, $d_i=\ell$, $a_i=\ell$ and $e_i=\ell+s_\ell$.
\item If $e$ is monotone, some matched $i_0$ with $d_{i_0}=\ell$ satisfies $i_0\le j$ for every
matched $j$ with $d_j=\ell$, and $e_{i_0}=\ell+s_\ell$.
\end{enumerate}
Moreover, for arbitrary $r$, $R$ and $\ell$: if $i_0$ is matched, $d_{i_0}=\ell$ and $i_0\le j$ for
every matched $j$ with $d_j=\ell$, then a coordinate $i$ with $d_i=\ell$ is least of its digit if and
only if $i=i_0$.
\end{lemma}

\begin{proof}
(a) Let $c=\ilay rR$ and let $v$ be the least layer in $[c,R)$ with $\mdig v=\ell$. As $c<R$, some
$j$ with $r_j>0$ has $e_j\tm a_j\le c\le v$, so $\act v\ne\emptyset$ and $\mdig v=a_i$ for some
$i\in\act v$; thus $r_i>0$, $a_i=\ell$ and $e_i-a_i\le v$. Since $v\mapsto\mdig v$ is monotone, every
$v'\in[c,v)$ has $\mdig{v'}<\ell$ and every $v'\in[c,v]$ has $\mdig{v'}\le\ell$; the counting formula
of the proof of \cref{cor:root-maps} gives $v\le s_\ell$ and $v+1\le s_{\ell+1}$, and the bound
proved there gives $s_\ell=s_{a_i}\le e_i-a_i\le v$. Hence $e_i=\ell+s_\ell$ and
$e_i<\ell+1+s_{\ell+1}$. If $\ell+s_\ell\le e_i<\ell+1+s_{\ell+1}$, then $d_i=\ell$: indeed $d_i\ge\ell$
by definition, and $d_i\ge\ell+1$ would give $d_i+s_{d_i}\ge\ell+1+s_{\ell+1}>e_i$, as $s$ is nondecreasing.

(b) By (a) the set of matched $j$ with $d_j=\ell$ is not empty; let $i_0$ be its least element and
$i$ the coordinate of (a). Monotonicity gives $e_{i_0}\le e_i=\ell+s_\ell$, and
$\ell+s_\ell=d_{i_0}+s_{d_{i_0}}\le e_{i_0}$ by the proof of \cref{cor:root-maps}.

For the last assertion, if $i$ is least of its digit, then $i<i_0$ contradicts the minimality of
$i_0$, and $i>i_0$ contradicts the definition, with $j=i_0$. Conversely a matched $j<i_0$ with
$d_j=\ell$ would contradict the minimality of $i_0$.
\end{proof}

\begin{proposition}\label{prop:leading}
Let $p$ be prime, $r\in\Ie$ and $R\ge1$.
\begin{enumerate}[label=(\alph*)]
\item $\lead rR\in\Tset{D_{r,R}}$.
\item For every $\alpha\in\Tset{D_{r,R}}$, $\ws(\alpha)\le\ws(\lead rR)$, and
$\ws(\alpha)=\ws(\lead rR)$ implies $\alpha=\lead rR$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\lambda=\lead rR$ and $q_i=p^{d_i}$. Three facts on $\red$ are used, for $q>0$: if
$\red_q(a)=b<q$ then $a=b$, and if $\red_q(a)=b<pq$ then $b\le a$, both read off from the two cases
of the definition; and if $q\le a$, then $\red_q(a+h(p-1)q)=\red_q(a)$ for every $h\in\N$, by
induction on $h$ using $\red_q(a'-(p-1)q)=\red_q(a')$ for $a'\ge pq$ (\cref{lem:remainder-mod-p}).
By \cref{cor:root-maps}, $r_i<pq_i$ whenever $r_i>0$.

(a) If $r_i=0$, then $i$ is not matched and $\lambda_i=0$. Let $r_i>0$. If $i$ is not least of its
digit, $\red_{q_i}(\lambda_i)=\red_{q_i}(r_i)=r_i$ as $r_i<pq_i$. If it is, then $a_i=d_i$ gives
$q_i\le r_i$, and $\red_{q_i}(r_i+h_{d_i}(p-1)q_i)=\red_{q_i}(r_i)=r_i$. For the fibre sums let
$\ell\in\N$. If $h_\ell=0$, then $\lambda=r$ on $\fib\ell$. Otherwise let $i_0$ be the least matched
coordinate with $d_{i_0}=\ell$, which exists by \cref{lem:matched}(a); then $i_0\in\fib\ell$, and by the last assertion of \cref{lem:matched},
$\lambda_i=r_i+\ind{i=i_0}h_\ell\wt\ell$ for $i\in\fib\ell$. In both cases
$\sum_{i\in\fib\ell}\lambda_i=\sum_{i\in\fib\ell}r_i+h_\ell\wt\ell$.

(b) Fix $\ell<E$ and $\alpha\in\Tset{D_{r,R}}$. For $i\in\fib\ell$ we have $\red_{p^\ell}(\alpha_i)=r_i<p^{\ell+1}$, so
$r_i\le\alpha_i$; if $i$ is not matched, then $a_i\ne d_i$, and $a_i\le d_i$ by the proof of \cref{cor:root-maps}, so
$r_i<p^{\ell}$ and $\alpha_i=r_i$. If $h_\ell=0$, the fibre condition
$\sum_{\fib\ell}\alpha_i=\sum_{\fib\ell}r_i$ and $\alpha\ge r$ give $\alpha=r=\lambda$ on $\fib\ell$.
If $h_\ell>0$, take $i_0$ as in (a) and put $\delta_i=\alpha_i-r_i$ for $i\in\fib\ell$. Then
$\sum_{\fib\ell}\delta_i=h_\ell\wt\ell$, and $\delta_i>0$ only for matched $i$, which satisfy
$i\ge i_0$; so $(n-i)\delta_i\le(n-i_0)\delta_i$ for every $i\in\fib\ell$ and
\[
\sum_{i\in\fib\ell}(n-i)\alpha_i=\sum_{i\in\fib\ell}(n-i)r_i+\sum_{i\in\fib\ell}(n-i)\delta_i
\le\sum_{i\in\fib\ell}(n-i)r_i+(n-i_0)h_\ell\wt\ell=\sum_{i\in\fib\ell}(n-i)\lambda_i .
\]
In case of equality $(n-i)\delta_i=(n-i_0)\delta_i$ for every $i\in\fib\ell$, so $\delta_i=0$ for
matched $i\ne i_0$, since then $i_0<i<n$; hence $\alpha_i=\lambda_i$ for $i\ne i_0$, and for $i_0$ by
the equal fibre sums. Both $\alpha$ and $\lambda$ vanish off $\{i:r_i>0\}$, which is the disjoint
union of the fibres $\fib\ell$, $\ell<E$, so $\ws(\alpha)$ and $\ws(\lambda)$ are the sums over
$\ell<E$ of the fibre sums above. The inequality follows, and equality of the totals forces equality
in every fibre, hence $\alpha=\lambda$.
\end{proof}

The pair $(r,R)$ is recovered from $\ilay rR$ and $\lead rR$ digit by digit. Equal first layers give
equal start exponents at the digit $0$. If the start exponents of two pairs agree at a digit $\ell$
that receives lifts for one of them, the least matched coordinate $i_0$ of $\ell$ has
$e_{i_0}=\ell+s_\ell$ (\cref{lem:matched}), so it carries the digit $\ell$ for both pairs; its entry of
the leading exponent is $r_{i_0}$ plus the excess $h_\ell\wt\ell$, and $\red_{p^\ell}$ recovers
$r_{i_0}$ from it, so both pairs have the same lift count at $\ell$ and the same start exponent at
$\ell+1$. Once the lift counts agree, so do the digits, $\red$ recovers each $r_i$ from the leading
exponent, and $R=s_E$.

\begin{proposition}\label{prop:recover}
Let $p$ be prime, $e$ monotone, $r,r'\in\Ie$ and $R,R'\ge1$ with $\ilay rR=\ilay{r'}{R'}$ and
$\lead rR=\lead{r'}{R'}$. Then $r=r'$ and $R=R'$.
\end{proposition}

\begin{proof}
Primes denote the data of $(r',R')$, and $\lambda=\lead rR=\lambda'$. We show $h_\ell=h'_\ell$ by
strong induction on $\ell$. If it holds below $\ell$, then $s_\ell=s'_\ell$, as $s_0=s'_0$. We first
show: if $s_\ell=s'_\ell$ and $h_\ell>0$, then $h'_\ell=h_\ell$. Let $i_0$ be as in
\cref{lem:matched}(b) for $(r,R)$. Then $e_{i_0}=\ell+s'_\ell<\ell+1+s'_{\ell+1}$, so $d'_{i_0}=\ell$
as in the proof of \cref{lem:matched}(a). By the last assertion of \cref{lem:matched}, $i_0$ is least
of its digit for $(r,R)$, so $\lambda_{i_0}=r_{i_0}+h_\ell\wt\ell>r_{i_0}$, as
$\wt\ell=(p-1)p^\ell>0$. If $r'_{i_0}=0$, then $\lambda'_{i_0}=0$, which is impossible; so
$r'_{i_0}>0$, and the proof of \cref{prop:leading}(a) gives
$r_{i_0}=\red_{p^\ell}(\lambda_{i_0})=\red_{p^\ell}(\lambda'_{i_0})=r'_{i_0}$. Now
$\lambda'_{i_0}=r_{i_0}+\ind{i_0\text{ least of its digit for }(r',R')}h'_\ell\wt\ell$: the indicator
cannot be $0$, since $\lambda_{i_0}>r_{i_0}$, and then $h'_\ell\wt\ell=h_\ell\wt\ell$ gives
$h'_\ell=h_\ell$. In the induction step, if $h_\ell>0$ this applies; if $h'_\ell>0$ it applies with
the two pairs exchanged, since the hypotheses are symmetric; and if $h_\ell=h'_\ell=0$ there is
nothing to show.

Hence $s=s'$, and $d=d'$, as $d$ is defined from $s$ and $e$. Let $i<n$. If $r_i=0$, then
$r'_i\le\lambda'_i=\lambda_i=0$; symmetrically $r'_i=0$ implies $r_i=0$. If $r_i>0$ and $r'_i>0$,
then $r_i=\red_{p^{d_i}}(\lambda_i)=\red_{p^{d'_i}}(\lambda'_i)=r'_i$. Finally
$R=s_E=s'_E=R'$ by \cref{cor:root-maps}.
\end{proof}

Let $c_*$ be the largest first layer among the roots of top degree $d$ in a combination. Multiplication
by $p^{c_*\tm1}$ kills the top differences of the roots of degree $d$ with a smaller first layer and
turns those of the roots with first layer $c_*$ into the indicators of their top index sets
(\cref{cor:root-maps}). A leading exponent determines its pair only together with the first layer
(\cref{prop:recover}), so the first layer is fixed before the weighted sum is maximised: among the roots
of degree $d$ with first layer $c_*$, the leading exponent of largest weighted sum lies in the top index set of no other root of degree $d$ with first layer $c_*$.

\begin{theorem}\label{thm:no-cancellation}
Let $p$ be prime and $e$ monotone.
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a finite set of pairs $z=(r_z,R_z)\in\N^n\times\N$ with $r_z\in\Ie$ and $R_z\ge1$, let
$\gamma\colon\N^n\times\N\to\Z$ with $p\nmid\gamma(z)$ for $z\in S$, and let $d\in\N$ with
$d_z=\rd{R_z}{r_z}\le d$ for every $z\in S$, with equality for some $z\in S$. Put
$c_*=\max\{\ilay{r_z}{R_z}:z\in S,\ d_z=d\}$ and $F=\sum_{z\in S}\gamma(z)\rootof{r_z}{R_z}$. Then there
is $\alpha\in\N^n$ with $\abs\alpha=d$ and $p^{c_*\tm1}\md\alpha F(0)\ne0$; in particular there is
$\alpha\in\N^n$ with $\abs\alpha=d$ and $\md\alpha F(0)\ne0$.
\item Let $R,k\in\N$ and $a\colon\N^n\times\N\to\N$ with $a_{r,j}<p$ for all $r$ and $j$, such that
$\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\sroot rj$ has degree at most $k$. Then $\rd jr\le k$ for every
$r\in\Ie$ and $j\in[1,R]$ with $a_{r,j}\ne0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Write $c_z=\ilay{r_z}{R_z}$, $\lambda(z)=\lead{r_z}{R_z}$ and $\mathcal D_z=D_{r_z,R_z}$. The set
$Z=\{z\in S:d_z=d\}$ is not empty, so $c_*$ is attained and $Z_*=\{z\in Z:c_z=c_*\}$ is not empty.
Choose $z_0\in Z_*$ with $\ws(\lambda(z))\le\ws(\lambda(z_0))$ for every $z\in Z_*$, and put
$\alpha=\lambda(z_0)$. By \cref{prop:leading}(a), $\alpha\in\Tset{\mathcal D_{z_0}}$, so
$\abs\alpha=\deg\mathcal D_{z_0}=d_{z_0}=d$ by \cref{prop:top-degree,cor:root-maps}. Let
$t_z=p^{c_*\tm1}\gamma(z)\md\alpha\rootof{r_z}{R_z}(0)$ for $z\in S$.
\begin{itemize}
\item If $d_z<d$, then $\abs\alpha\ge d_z+1$ and $\rootof{r_z}{R_z}$ has degree at most $d_z$
(\cref{cor:root-maps}), so $t_z=0$ by \cref{lem:criterion}(c).
\item If $d_z=d$ and $c_z<c_*$, then $p^{c_*\tm1}=p^{c_*-1-c_z}p^{c_z}$ and
$p^{c_z}\md\alpha\rootof{r_z}{R_z}(0)=0$ by \cref{cor:root-maps}, so $t_z=0$.
\item If $z\in Z_*$, then $t_z=\gamma(z)\iotaN p(\ind{\alpha\in\Tset{\mathcal D_z}})$ by
\cref{cor:root-maps}. For $z=z_0$ this is $\gamma(z_0)\iotaN p(1)$. Let $z\ne z_0$ and suppose
$\alpha\in\Tset{\mathcal D_z}$. By \cref{prop:leading}(b) and the choice of $z_0$,
$\ws(\alpha)\le\ws(\lambda(z))\le\ws(\lambda(z_0))=\ws(\alpha)$, so $\alpha=\lambda(z)$. Then
$c_z=c_{z_0}$ and $\lambda(z)=\lambda(z_0)$, and \cref{prop:recover} gives $z=z_0$, a contradiction.
So $t_z=0$.
\end{itemize}
Since $\md\alpha$ is additive, $p^{c_*\tm1}\md\alpha F(0)=\sum_{z\in S}t_z=\gamma(z_0)\iotaN p(1)
=\iotaN p(\gamma(z_0)\bmod p)$, which is not $0$, because $\iotaN p$ is injective and
$p\nmid\gamma(z_0)$. If $\md\alpha F(0)$ were $0$, so would be $p^{c_*\tm1}\md\alpha F(0)$.

(b) Let $S$ be the set of $(r,j)$ with $r\in\Ie$, $1\le j\le R$ and $a_{r,j}\ne0$, and
$\gamma(r,j)=a_{r,j}(-1)^{j\tm\ilay rj}$; then $p\nmid\gamma(z)$ for $z\in S$, as $0<a_{r,j}<p$, and
the sum equals $F=\sum_{z\in S}\gamma(z)\rootof{r_z}{R_z}$. If some $z\in S$ had $d_z>k$, then (a) with
$d=\max_{z\in S}d_z\ge k+1$ would give $\alpha$ with $\abs\alpha=d$ and $\md\alpha F(0)\ne0$, contrary
to \cref{lem:criterion}(c).
\end{proof}

%% file: sections/roots.tex

For a single summand \cref{cor:root-maps} supplies a root of degree at most $\rd Rr$, namely
$\sroot rR$ with $p^{R-1}\sroot rR=\bmap r$. We now prove optimality simultaneously for all sums.
For $\sum_r\rep{\lambda_r}\bmap r$ the sum of the roots $\rep{\lambda_r}\sroot rR$ has degree at
most the largest $\rd Rr$ with $\lambda_r\ne0$. Conversely, every map $f\colon G\to\T$ with $f(0)=0$ and
$p^Rf=0$ is a combination of the $\sroot rj$, $1\le j\le R$, with digits below $p$
(\cref{prop:expansion}); for a root of $\sum_r\rep{\lambda_r}\bmap r$ the digits at $j=R$ are the
$\rep{\lambda_r}$, and \cref{thm:no-cancellation}(b) bounds the degree from below. The exact degrees
of the $\bmap r$ and of the roots, and the maps killed by $p$, follow after the proof.

\begin{proposition}\label{prop:expansion}
Let $p$ be prime.
\begin{enumerate}[label=(\alph*)]
\item Let $R\in\N$ and $f\colon G\to\T$ with $p^Rf=0$ and $f(0)=0$. Then there is
$a\colon\N^n\times\N\to\N$ with $a_{r,j}<p$ for all $r\in\N^n$ and $j\in\N$ and
\[
f=\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\,\sroot rj.
\]
\item Let $R\ge1$ and $a\colon\N^n\times\N\to\N$. Then
$p^{R-1}\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\,\sroot rj=\sum_{r\in\Ie}a_{r,R}\,\bmap r$.
\item Let $R\in\N$ and $a,a'\colon\N^n\times\N\to\N$ with $a_{r,j}<p$ and $a'_{r,j}<p$ for all
$r$ and $j$, and with $\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\sroot rj=\sum_{r\in\Ie}\sum_{j=1}^Ra'_{r,j}\sroot rj$.
Then $a_{r,j}=a'_{r,j}$ for every $r\in\Ie$ and $j\in[1,R]$.
\item Let $e$ be monotone, $R,k\in\N$ and $a\colon\N^n\times\N\to\N$ with $a_{r,j}<p$ for all $r$
and $j$. Then $\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\sroot rj$ has degree at most $k$ if and only if
$\rd jr\le k$ for every $r\in\Ie$ and $j\in[1,R]$ with $a_{r,j}\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We argue by induction on $R$, for all $f$ at once. For $R=0$ we have $f=0$, and $a=0$ will do.
Let $p^{R+1}f=0$ and $f(0)=0$. The map $g=p^Rf$ satisfies $pg=0$ and $g(0)=0$, so by
\cref{prop:binomial}(g) there is $c\colon\N^n\to\N$ with $c_r<p$ for every $r$ and
$g=\sum_{r\in\Ie}c_r\bmap r$. By \cref{cor:root-maps}, $p^R\sroot r{R+1}=\bmap r$ and
$\sroot r{R+1}(0)=0$ for $r\in\Ie$, so $h=\sum_{r\in\Ie}c_r\sroot r{R+1}$ satisfies $p^Rh=g=p^Rf$
and $h(0)=0$. The induction hypothesis applied to $f-h$ gives $a'$ with $a'_{r,j}<p$ and
$f-h=\sum_{r\in\Ie}\sum_{j=1}^Ra'_{r,j}\sroot rj$. Then $a_{r,R+1}=c_r$ and $a_{r,j}=a'_{r,j}$ for
$j\ne R+1$ will do, since splitting off the term $j=R+1$ of the inner sum gives $(f-h)+h=f$.

(b) Let $r\in\Ie$. By \cref{cor:root-maps}, $p^{R-1}\sroot rR=\bmap r$, and $p^{R-1}\sroot rj=0$ for
$1\le j\le R-1$. Multiplying the inner sum by $p^{R-1}$ therefore leaves only $a_{r,R}\bmap r$.

(c) By induction on $R$, the case $R=0$ being empty. Multiplying the equation by $p^{R-1}$, (b) and
\cref{prop:binomial}(h) give $a_{r,R}=a'_{r,R}$ for $r\in\Ie$; subtracting the terms with $j=R$ leaves
the equation for $R-1$.

(d) If the condition holds, every nonzero term has degree at most $k$ by \cref{cor:root-maps}, and so
has the sum (\cref{sec:differences}). The converse is \cref{thm:no-cancellation}(b).
\end{proof}

\begin{proof}[Proof of \cref{thm:least-degree}]
Let $p$, $e$, $R$ and $\lambda$ be as in the theorem, write $S$ for the set of $k\in\N$ for which a
map $Q\colon G\to\T$ of degree at most $k$ with $p^{R-1}Q=\sum_{r\in\Ie}\rep{\lambda_r}\bmap r$
exists, and $M=\max\{\rd Rr:r\in\Ie,\ \lambda_r\ne0\}$. We show $M\in S$ and $M\le k$ for every
$k\in S$.

First, $M\in S$. Let $Q_0=\sum_{r\in\Ie}\rep{\lambda_r}\,\sroot rR$. A term with $\lambda_r=0$ is
$0$; a term with $\lambda_r\ne0$ has degree at most $\rd Rr\le M$ by \cref{cor:root-maps} and
\cref{sec:differences}. So $Q_0$ has degree at most $M$, and $p^{R-1}Q_0=\sum_{r\in\Ie}
\rep{\lambda_r}\bmap r$, since $p^{R-1}\sroot rR=\bmap r$ for $r\in\Ie$ (\cref{cor:root-maps}).

Second, let $k\in S$, witnessed by $Q$, and put $f=Q-Q(0)$. Every $\bmap r$ with $r\in\Ie$ vanishes
at $0$ (\cref{prop:binomial}(d)), so evaluation at $0$ gives $p^{R-1}Q(0)=0$, and therefore
\[
p^{R-1}f=\sum_{r\in\Ie}\rep{\lambda_r}\bmap r,\qquad
p^Rf=\sum_{r\in\Ie}\rep{\lambda_r}\,(p\bmap r)=0
\]
by \cref{prop:binomial}(a). Moreover $f(0)=0$, and $f$ has degree at most $k$, as a difference of
$Q$ and a constant map. By \cref{prop:expansion}(a) there is $a$ with $a_{r,j}<p$ for all $r,j$
and $f=\sum_{r\in\Ie}\sum_{j=1}^Ra_{r,j}\sroot rj$, and by \cref{prop:expansion}(b)
\[
\sum_{r\in\Ie}a_{r,R}\,\bmap r=p^{R-1}f=\sum_{r\in\Ie}\rep{\lambda_r}\,\bmap r.
\]
Both coefficient families are below $p$, so \cref{prop:binomial}(h) gives $a_{r,R}=\rep{\lambda_r}$
for every $r\in\Ie$. Now let $r\in\Ie$ with $\lambda_r\ne0$. Then $a_{r,R}=\rep{\lambda_r}\ne0$,
and \cref{thm:no-cancellation}(b), applied to the expansion of $f$, which has degree at most $k$,
with $j=R\in[1,R]$, gives $\rd Rr\le k$. Taking the maximum over these $r$ gives $M\le k$.
\end{proof}

We record two consequences. Let $p$ be prime and let $e\in\N^n$ with $1\le e_i$ for every $i$ and
$e$ monotone. First, for $r\in\Ie$, $\abs r$ is the least $k\in\N$ such that $\bmap r$ has degree at
most $k$, and for every $R\ge1$, $\rd Rr$ is the least $k\in\N$ such that $\rootof rR$ has degree at
most $k$, and also the least $k\in\N$ such that $\sroot rR$ has degree at most $k$. Indeed, for
$\lambda_r=1$ and $\lambda_s=0$ ($s\ne r$), \cref{thm:least-degree} says that $\rd Rr$ is the least
$k$ for which some $Q$ of degree at most $k$ satisfies $p^{R-1}Q=\bmap r$. Such maps of degree at most
$\rd Rr$ are $\bmap r$ for $R=1$ (\cref{prop:binomial}(c)), where $\rd1r=\abs r$, and $\sroot rR$
(\cref{cor:root-maps}), so these bounds are least; and $\rootof rR=\pm\sroot rR$ has the same degree
bounds. Second, for $k\in\N$ and $P\colon G\to\T$, the map $P$ has degree at most $k$, $P(0)=0$ and
$pP=0$ if and only if there is $c\colon\N^n\to\N$ with $c_r<p$ for every $r\in\N^n$ and
\[
P=\sum_{r\in\Ie,\ \abs r\le k}c_r\,\bmap r.
\]
If $P$ has the three properties, \cref{prop:binomial}(g) gives $P=\sum_{r\in\Ie}c_r\bmap r$ with
$c_r<p$. For $c_r\ne0$, \cref{thm:least-degree} with $R=1$ and $\lambda_s=c_s\bmod p$ (so
$\rep{\lambda_s}=c_s$) gives $\abs r=\rd1r\le k$, so only terms with $\abs r\le k$ remain.
Conversely each such $\bmap r$ has degree at most $k$, vanishes at $0$ and is killed by $p$
(\cref{prop:binomial}(a),(c),(d), \cref{sec:differences}).

The same expansion gives the least degree of a root of an arbitrary map in place of
$\sum_r\rep{\lambda_r}\bmap r$, with $p^s$ and its multiples by numbers prime to $p$ in place of $p^{R-1}$.

\begin{corollary}\label{cor:shifted-roots}
Let $p$ be prime, $s,t\in\N$ and $P\colon G\to\T$ with $p^t(P-P(0))=0$.
\begin{enumerate}[label=(\alph*)]
\item There is $a\colon\N^n\times\N\to\N$ with $a_{r,j}<p$ for all $r$ and $j$ and
\[
P-P(0)=\sum_{r\in\Ie}\sum_{j=1}^ta_{r,j}\,p^s\sroot r{j+s},
\]
and if $a'$ is a second such function, then $a_{r,j}=a'_{r,j}$ for every $r\in\Ie$ and $j\in[1,t]$.
\item Let $e$ be monotone and $a$ as in (a). Then the least $k\in\N$ for which some $Q\colon G\to\T$ of
degree at most $k$ satisfies $p^sQ=P$ is the largest $\rd{j+s}r$ over the $(r,j)\in\Ie\times[1,t]$
with $a_{r,j}\ne0$, or $0$ if there is none. For every $u\ge1$ with $p\nmid u$, the same number is the
least $k$ for which some $Q$ of degree at most $k$ satisfies $p^suQ=P$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Choose $f\colon G\to\T$ with $p^sf=P-P(0)$ and $f(0)=0$, dividing representatives in $\R$ by
$p^s$. Then $p^{t+s}f=0$, and \cref{prop:expansion}(a) writes $f$ with digits below $p$ in the
$\sroot rj$, $j\le t+s$; multiplying by $p^s$ removes the terms with $j\le s$ (\cref{cor:root-maps}),
which gives the expansion. Uniqueness follows as in \cref{prop:expansion}(c), since
$p^{j-1}\,p^s\sroot r{j+s}=\bmap r$ and $p^j\,p^s\sroot r{j+s}=0$.

(b) Let $M$ be the stated maximum. The map $\sum_{r,j}a_{r,j}\sroot r{j+s}$ plus a constant $c$ with
$p^sc=P(0)$ has degree at most $M$ by \cref{cor:root-maps} and is a root. Conversely let $p^sQ=P$ with
$Q$ of degree at most $k$. Then $p^{t+s}(Q-Q(0))=0$, and the digits of $Q-Q(0)$ given by
\cref{prop:expansion}(a) at the places $j+s$, $j\in[1,t]$, are the $a_{r,j}$ by the uniqueness in (a);
\cref{prop:expansion}(d) gives $\rd{j+s}r\le k$ wherever $a_{r,j}\ne0$. For the multiple $p^su$, note
that $uQ$ has degree at most $k$ whenever $Q$ has, and that every map of degree at most $k$ is $u$
times a map of degree at most $k$ by \cref{cor:exponent}(c), whose proof applies to every monotone $e$
by the form of \cref{thm:structure} without $1\le e_i$ (\cref{sec:intro}).
\end{proof}

%% file: sections/poly.tex

On $\Zm4$ (\cref{sec:intro}) the optimal roots of $\bmap1$ for $R=1,2,3$ have degrees $1,1,2$ and
cannot be chosen as successive halves of one another. A generator of the maps
of degree at most $k$ is therefore chosen afresh for each $k$: for each $r\in\Ie$ we take the deepest
root of $\bmap r$ that degree $k$ allows, without asking how it relates to the generator chosen for
$k-1$. This section inverts the degree bound $\rd Rr\le k$ into the exponent $\ordexp kr$, proves
\cref{thm:structure}(a) by a spanning argument and a descent for integral relations, and reads off
the number of nontrivial factors, the exponent of the group and the roots of order prime to $p$.
The relations of \cref{prop:relations} are used again in \cref{sec:dual}.

\begin{lemma}\label{lem:order-exponent}
Let $r\in\N^n$ and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $1\le\ordexp kr$, then $\rd{\ordexp kr}r\le k$.
\item If $p$ is prime, $r\in\Ie$ and $R\ge1$, then $R\le\ordexp kr$ if and only if $\rd Rr\le k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the defining property of the largest element of the search range $\{0,\dots,k+E\}$ of
\cref{def:objects}. (b) If $R\le\ordexp kr$, then $\ordexp kr\ge1$, and since $\rd Rr$ is
nondecreasing in $R$ (it adds the numbers $\lw vr\ge0$ over $v\in[1,R)$), (a) gives
$\rd Rr\le\rd{\ordexp kr}r\le k$. Conversely let $\rd Rr\le k$. With $c=\ilay rR$ and $h_\ell$ as
in \cref{sec:lead}, \cref{cor:root-maps} gives $\rd Rr=\abs r+\sum_{\ell<E}h_\ell\wt\ell$ and
$\sum_{\ell<E}h_\ell=R\tm c$; as $\wt\ell\ge1$, $\rd Rr\ge R\tm c$. Since $r\ne0$, some $i$ has
$r_i>0$, and $c\le e_i\tm a_i\le E$. Hence $R\le\rd Rr+E\le k+E$, so $R$ lies in the search range
and $R\le\ordexp kr$.
\end{proof}

For $p\ne0$, $k\in\N$ and $r\in\N^n$ let $\Qr r=\sroot r{\ordexp kr}$ if $\ordexp kr\ge1$ and
$\Qr r=0$ otherwise. In paragraph (1) of the proof of \cref{thm:structure}(a) below we show, using only
\cref{cor:root-maps}, \cref{lem:order-exponent} and \cref{prop:binomial}, that for $p$ prime and
$r\in\Ie$ the map $\Qr r$ has degree at most $k$, vanishes at $0$, has additive order
$p^{\ordexp kr}$ and satisfies $p^{\ordexp kr-1}\Qr r=\bmap r$ if $\ordexp kr\ge1$. The following
proposition uses these facts.

\begin{proposition}\label{prop:relations}
Let $p$ be prime, $k\in\N$ and $D\colon\N^n\to\Z$ with $\sum_{r\in\Ie}D_r\Qr r=0$. Then
$p^{\ordexp kr}\mid D_r$ for every $r\in\Ie$.
\end{proposition}

\begin{proof}
We show by induction on $t\in\N$: if $p^tD_r\Qr r=0$ for every $r\in\Ie$, then $D_r\Qr r=0$ for every
$r\in\Ie$. The case $t=0$ is trivial. Let $p^{t+1}D_r\Qr r=0$ for every $r\in\Ie$. For each $r\in\Ie$
there is $c_r\in\Z$ with $p^tD_r\Qr r=c_r\bmap r$: if $\ordexp kr=l+1\ge1$, the order $p^{l+1}$ of
$\Qr r$ divides $p\cdot p^tD_r$, so $p^tD_r=p^lc_r$ for some $c_r$ and
$p^tD_r\Qr r=c_r\,p^l\Qr r=c_r\bmap r$; if $\ordexp kr=0$, then $\Qr r=0$ and $c_r=0$. Now
$\sum_{r\in\Ie}c_r\bmap r=p^t\sum_{r\in\Ie}D_r\Qr r=0$, and \cref{prop:binomial}(e) gives, for
$s\in\Ie$, $\iotaN p(c_s\bmod p)=\md s\bigl(\sum_{r\in\Ie}c_r\bmap r\bigr)(0)=0$; as $\iotaN p$ is
injective, $p\mid c_s$, and $p^tD_s\Qr s=0$ by \cref{prop:binomial}(a). The induction hypothesis
now gives the claim.

Put $t=\max(\{0\}\cup\{\ordexp kr:r\in\Ie\})$. Then $p^tD_r\Qr r=D_rp^{t-\ordexp kr}\,
p^{\ordexp kr}\Qr r=0$ for every $r\in\Ie$, so the claim gives $D_r\Qr r=0$, and the order
$p^{\ordexp kr}$ of $\Qr r$ divides $D_r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:structure}(a)]
Let $p$ be prime, $e\in\N^n$ with $1\le e_i$ for every $i$ and $e$ monotone, and $k\in\N$. We show
that the family $(\Qr r)_{r\in\N^n}$ defined above has the three properties of
\cref{thm:structure}(a). Write $\ell_r=\ordexp kr$.

(1) Let $r\in\Ie$. If $\ell_r\ge1$, then by \cref{cor:root-maps} the map $\Qr r=\sroot r{\ell_r}$
has degree at most $\rd{\ell_r}r$, which is at most $k$ by \cref{lem:order-exponent}(a), and
$\Qr r(0)=0$, $p^{\ell_r}\Qr r=0$ and $p^{\ell_r-1}\Qr r=\bmap r$. Since $\bmap r\ne0$
(\cref{prop:binomial}(d)) and $p$ is prime, the order of $\Qr r$ divides $p^{\ell_r}$ and does not
divide $p^{\ell_r-1}$, so it equals $p^{\ell_r}$. If $\ell_r=0$, then $\Qr r=0$ has degree at most
$k$, vanishes at zero and has order one. No root identity is required.

(2) First a bound for the torsion of $f-f(0)$. Let $K$ and $B$ be abelian groups, $N\ge1$
with $Na=0$ for every $a\in K$, and $f\colon K\to B$ of degree at most $k$. Then
$N^k(f(x)-f(0))=0$ for every $x\in K$. Indeed, Newton's formula
$g(y+Nh)=\sum_{j=0}^N\binom Nj\fd h^jg(y)$ and $Nh=0$ give
$N\fd hg=-\sum_{0\le j<N-1}\binom N{j+2}\fd h^{j+2}g$ for every $g\colon K\to B$. By induction on $t$
it follows that $N^t\fd h\fd{h_1}\cdots\fd{h_s}f=0$ whenever $k\le s+t$: for $t=0$ this is a
difference of length $s+1\ge k+1$, and for $t+1$ the formula writes $N^{t+1}\fd hF$, with
$F=\fd{h_1}\cdots\fd{h_s}f$, as a sum of multiples of $N^t\fd h\bigl(\fd h^{j+1}F\bigr)$, which vanish
by the case $t$, since $\fd h^{j+1}F$ is a difference of $f$ along a list of length $s+j+1\ge s+1$.
Take $t=k$, $s=0$, $h=x$ and evaluate at $0$. On $G$ we have $p^Ea=0$ for every $a$, so with $N=p^E$
we obtain $p^{Ek}P=0$ for every $P\colon G\to\T$ of degree at most $k$ with $P(0)=0$; a bound of
this kind, $N^k$ for a group of exponent $N$, is Lemma~B.2 of \cite[p.~80]{JamneshanShalomTao2026}.

Next we show, by induction on $m\in\N$: every $P\colon G\to\T$ of degree at most $k$ with $P(0)=0$
and $p^mP=0$ is $\sum_{r\in\Ie}A_r\Qr r$ for some $A\colon\N^n\to\N$. For $m=0$, $P=0$ and $A=0$.
Let $p^{m+1}P=0$. By \cref{prop:expansion}, $P=\sum_{r\in\Ie}\sum_{j=1}^{m+1}a_{r,j}\sroot rj$ with
all $a_{r,j}<p$, and $p^mP=\sum_{r\in\Ie}a_{r,m+1}\bmap r$. For $r\in\Ie$ with $a_{r,m+1}\ne0$,
\cref{thm:no-cancellation}(b) gives $\rd{m+1}r\le k$, hence $m+1\le\ell_r$ by
\cref{lem:order-exponent}(b). Put
\[
C=\sum_{r\in\Ie}a_{r,m+1}\,p^{\ell_r\tm(m+1)}\,\Qr r.
\]
For $r\in\Ie$ with $a_{r,m+1}\ne0$ we have $p^m\,p^{\ell_r\tm(m+1)}=p^{\ell_r-1}$, so (1) gives
$p^m\cdot a_{r,m+1}p^{\ell_r\tm(m+1)}\Qr r=a_{r,m+1}\bmap r$; hence $p^mC=p^mP$. By (1), $C$ has
degree at most $k$ and $C(0)=0$, so the induction hypothesis applies to $P-C$ and gives $A'$ with
$P-C=\sum_{r\in\Ie}A'_r\Qr r$; then $A_r=A'_r+a_{r,m+1}p^{\ell_r\tm(m+1)}$ will do.

Now let $P$ have degree at most $k$ and $P(0)=0$. By the torsion bound $p^{Ek}P=0$, so
$P=\sum_{r\in\Ie}A_r\Qr r$ for some $A$. Put $A'_r=A_r\bmod p^{\ell_r}$ for $r\in\Ie$. For every
$r\in\Ie$, annihilation by $p^{\ell_r}$ gives $A_r\Qr r=A'_r\Qr r$. Thus the sum is unchanged, and
the extension of $A'$ by zero has the required support. If $A''$ is a second such function, then
$\sum_{r\in\Ie}(A''_r-A'_r)\Qr r=0$, and \cref{prop:relations} gives $p^{\ell_r}\mid A''_r-A'_r$ for
$r\in\Ie$. Both numbers lie in $[0,p^{\ell_r})$, so $A''_r=A'_r$; off $\Ie$ both vanish.

(3) Let $m\ge1$, let $P\colon G\to\T$ have degree at most $k$ and let $A\colon\N^n\to\N$ satisfy
$P-P(0)=\sum_{r\in\Ie}A_r\Qr r$, where $P(0)$ also denotes the constant map. Put $s=\vp(m)$ and
$\mu_r=\min(s,\ell_r)$; then $p^s\mid m$.

Suppose that $mS=P$ with $S$ of degree at most $k$. By (2), $S-S(0)=\sum_{r\in\Ie}B_r\Qr r$ for some
$B\colon\N^n\to\N$, so $\sum_{r\in\Ie}(A_r-mB_r)\Qr r=P-P(0)-m(S-S(0))=0$, and
\cref{prop:relations} gives $p^{\ell_r}\mid A_r-mB_r$. As $p^{\mu_r}$ divides $p^{\ell_r}$ and
$mB_r$, it divides $A_r$.

Conversely suppose $p^{\mu_r}\mid A_r$ for every $r\in\Ie$, and write $m=p^sm'$ with $p\nmid m'$.
For $r\in\Ie$ we find $T_r$ of degree at most $k$ with $mT_r=A_r\Qr r$. Write $A_r=p^{\mu_r}c$. If
$\ell_r\le s$, then $A_r\Qr r=c\,p^{\ell_r}\Qr r=0$ and $T_r=0$ will do. If $\ell_r>s$, then
$A_r=p^sc$, and as $m'$ is prime to $p^{\ell_r}>1$ there are $u,q\in\N$ with $m'u=1+p^{\ell_r}q$.
Put $T_r=cu\,\Qr r$, of degree at most $k$ by (1); then $mcu=p^sc+p^{\ell_r}p^scq$, so
$mT_r=p^sc\,\Qr r=A_r\Qr r$. Finally choose $t\in\T$ with $mt=P(0)$: if $y\in\R$ represents $P(0)$,
then $t=y/m$ does. The map $S=\sum_{r\in\Ie}T_r+t$ has degree at most $k$, and
$mS=\sum_{r\in\Ie}A_r\Qr r+P(0)=P$.
\end{proof}

\begin{corollary}\label{cor:exponent}
Let $p$ be prime, $e\in\N^n$ and $k\in\N$, and let $L$ be the largest $\ordexp kr$ with
$r\in\Ie$, with $L=0$ if $\Ie=\emptyset$.
\begin{enumerate}[label=(\alph*)]
\item Let $1\le e_i$ for every $i$. For $N\in\N$, $NP=0$ for every
$P\colon G\to\T$ of degree at most $k$ with $P(0)=0$ if and only if $p^L\mid N$. The exponent of the
group of these maps, the least $N\ge1$ with $NP=0$ for all of them, is $p^L$.
\item For $r\in\Ie$, $\ordexp kr\ge1$ if and only if $\abs r\le k$, and the number of $r\in\Ie$
with $p^{\ordexp kr}>1$ equals the number of $r\in\Ie$ with $\abs r\le k$.
\item Let $1\le e_i$ for every $i$ and $e$ be monotone, let $m\ge1$ with $p\nmid m$, and let
$P\colon G\to\T$ have degree at most $k$. Then $P=mS$ for some $S\colon G\to\T$ of degree at
most $k$.
\item Let $r\in\Ie$ and $i$ with $r_i>0$. Then $\rd Rr\ge\sum_jr_j+\bigl(R\tm(e_i-a_i)\bigr)(p-1)$ for
every $R\in\N$, and if $\sum_jr_j\le k$, then $\ordexp kr\le e_i-a_i+\fl{(k-\sum_jr_j)/(p-1)}$.
\item Let $n>0$, $1\le e_i$ for every $i$ and $k\ge1$. Then $L=E+\fl{(k-1)/(p-1)}$, there is $i$ with
$e_i=E$ such that the index $1_i$ with $1$ at $i$ and $0$ elsewhere lies in $\Ie$ and has
$\ordexp k{1_i}=L$, and the exponent of (a) is $p^{E+\fl{(k-1)/(p-1)}}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We use \cref{thm:structure}(a) in its form for $e$ in any order (\cref{sec:intro}). Let $NP=0$ for all such $P$. If $\Ie=\emptyset$, then $p^L=1$ divides $N$. Otherwise choose
$r\in\Ie$ with $\ordexp kr=L$; by \cref{thm:structure}(a)(1), $\Qr r$ is such a map of order $p^L$,
so $p^L\mid N$. If $p^L\mid N$, write $P=\sum_{r\in\Ie}A_r\Qr r$ by \cref{thm:structure}(a)(2); the
order $p^{\ordexp kr}$ of each $\Qr r$ divides $p^L$, so $NP=0$. Hence $p^L$ is the least positive
annihilator. (b) By \cref{lem:order-exponent}(b) with $R=1$ and $\rd1r=\abs r$, $\ordexp kr\ge1$ if
and only if $\abs r\le k$, and $p^{\ordexp kr}>1$ if and only if $\ordexp kr\ge1$. (c) By
\cref{thm:structure}(a)(2), $P-P(0)=\sum_{r\in\Ie}A_r\Qr r$ for some $A$. As $\vp(m)=0$, the
condition of \cref{thm:structure}(a)(3) is $p^0\mid A_r$, which holds. (d) For $v\ge e_i-a_i$ the
coordinate $i$ is eligible in layer $v$, so $\lw vr\ge(p-1)p^{a_i}\ge p-1$; as $e_i-a_i\ge1$, summing
over $v\in[e_i-a_i,R)$ gives the first bound. If $\ell=\ordexp kr\ge1$, then $\rd\ell r\le k$
(\cref{lem:order-exponent}(a)), and the first bound gives the second. (e) For $r=1_i$ we have
$a_i=0$ and $\rd R{1_i}=1+(R\tm e_i)(p-1)$, so $\ordexp k{1_i}=e_i+\fl{(k-1)/(p-1)}$ by
\cref{lem:order-exponent}(b); this is largest where $e_i=E$. For every $r\in\Ie$, (d) with
$e_i-a_i\le E$ and $\sum_jr_j\ge1$ gives $\ordexp kr\le E+\fl{(k-1)/(p-1)}$ if $\sum_jr_j\le k$,
and $\ordexp kr=0$ otherwise by (b). The exponent follows from (a).
\end{proof}

%% file: sections/dual.tex

We take $A=G$ and $B=\T$ in \cref{lem:pairing}, with $p$ prime, $1\le e_i$ for every $i$ and $e$
monotone, fix $k\in\N$, and use the maps $\Qr r$ of \cref{sec:poly}, for which the proof there
establishes \cref{thm:structure}(a); in particular, for $r\in\Ie$, $\Qr r$ has degree at most $k$,
$\Qr r(0)=0$ and $p^{\ordexp kr}\Qr r=0$, and (a)(2) holds for this family. Write
$M=\prod_{r\in\Ie}\Zm{p^{\ordexp kr}}$ and define additive maps
\[
\Phi\colon\Aug/\Aug^{k+1}\to\T^{\Ie},\quad\Phi(z)_r=\qfun{\Qr r}(z),\qquad
J\colon M\to\T^{\Ie},\quad J(\mu)_r=\iotaN{p^{\ordexp kr}}(\mu_r).
\]
The orders of the $\Qr r$ imply that $\Phi$ takes values in $J(M)$. Separation by characters proves
injectivity, and a second separation argument proves surjectivity onto $J(M)$.

\begin{proof}[Proof of \cref{thm:structure}(b)]
The map $J$ is injective, since each $\iotaN N$ is.

Next, $\Phi$ takes values in the range of $J$. Let $z=y+\Aug^{k+1}$. By \cref{lem:pairing}(a),
$p^{\ordexp kr}\Phi(z)_r=\rfun{(p^{\ordexp kr}\Qr r)}(y)=\rfun0(y)=0$, so $\Phi(z)_r$
is a value of $\iotaN{p^{\ordexp kr}}$ by \cref{prop:binomial}(f). Moreover
$\Phi([x]-1+\Aug^{k+1})_r=\Qr r(x)-\Qr r(0)=\Qr r(x)$ by \cref{lem:pairing}(b).

Next, $\Phi$ is injective. Let $\Phi(z)=0$ and suppose $z\ne0$. As $\Q/\Z$ is divisible, a map
from the cyclic group generated by $z$ to $\Q/\Z$ that is nonzero at $z$ extends to an additive
$c\colon\Aug/\Aug^{k+1}\to\Q/\Z$; composed with the injection $\Q/\Z\to\T$ it gives $\chi$ with
$\chi(z)\ne0$, and $P=\cmap\chi$ has degree at most $k$, $P(0)=0$ and $\qfun P(z)=\chi(z)\ne0$ by
\cref{lem:pairing}(c). But $P=\sum_{r\in\Ie}A_r\Qr r$ with $A_r\in\N$ by \cref{thm:structure}(a)(2),
and for $z=y+\Aug^{k+1}$ the additivity in \cref{lem:pairing}(a) gives
$\qfun P(z)=\sum_{r\in\Ie}A_r\rfun{\Qr r}(y)=\sum_{r\in\Ie}A_r\Phi(z)_r=0$, a contradiction.

Finally, every value of $J$ is a value of $\Phi$. Suppose that $J(\mu)$ is not a value of $\Phi$
for some $\mu\in M$. Then $\mu\notin H=J^{-1}(\Phi(\Aug/\Aug^{k+1}))$, and as before there is a
character of $M/H$ with values in $\Q/\Z$ that is nonzero at $\mu+H$; composing with $M\to M/H$
and the injection $\Q/\Z\to\T$ gives an additive $\psi\colon M\to\T$ with $\psi(H)=0$ and
$\psi(\mu)\ne0$. Let $1_r\in M$ be the element with coordinate $1$ at $r$ and $0$ elsewhere.
As $p^{\ordexp kr}1_r=0$, \cref{prop:binomial}(f) gives
$\nu_r\in\Zm{p^{\ordexp kr}}$ with $\psi(1_r)=\iotaN{p^{\ordexp kr}}(\nu_r)$, and
$\psi(\mu')=\sum_r\rep{\mu'_r}\,\psi(1_r)$ for every $\mu'\in M$. For $x\in G$ choose
$\mu'$ with $J(\mu')=\Phi([x]-1+\Aug^{k+1})$; then $\mu'\in H$ and
$\iotaN{p^{\ordexp kr}}(\mu'_r)=\Qr r(x)$. For $a,b\in\Zm N$ we have in $\T$
$\rep a\,\iotaN N(b)=\iotaN N(ab)=\rep b\,\iotaN N(a)$, so
\[
0=\psi(\mu')=\sum_{r\in\Ie}\rep{\mu'_r}\,\iotaN{p^{\ordexp kr}}(\nu_r)
=\sum_{r\in\Ie}\rep{\nu_r}\,\Qr r(x).
\]
Hence $\sum_{r\in\Ie}\rep{\nu_r}\Qr r=0$, and \cref{prop:relations} gives
$p^{\ordexp kr}\mid\rep{\nu_r}<p^{\ordexp kr}$, so $\nu_r=0$ for all $r$. Then $\psi=0$,
contradicting $\psi(\mu)\ne0$.

Thus $\Phi$ and $J$ are injective with the same range, and $J^{-1}\circ\Phi$ is an additive
isomorphism $\Aug/\Aug^{k+1}\to M$. Together with \cref{thm:structure}(a), proved in
\cref{sec:poly}, this proves \cref{thm:structure}.
\end{proof}

With the form of \cref{thm:structure}(a) without $1\le e_i$ (\cref{sec:intro}), the proof above gives the isomorphism explicitly: for $p$ prime, $e$ monotone and
$k\in\N$, with $\Phi$ and $J$ defined as above, $\Phi$ and $J$ have the same range, and there is an
additive isomorphism $\theta\colon\Aug/\Aug^{k+1}\to M$ with $J\circ\theta=\Phi$, that is,
$\theta=J^{-1}\circ\Phi$.

Under the hypotheses of \cref{thm:structure} the group $\Poly k^0(G,\T)$ of \cref{cor:duality} has the
same cyclic factors: there is an additive isomorphism
$\Poly k^0(G,\T)\to\prod_{r\in\Ie}\Zm{p^{\ordexp kr}}$, and
$\card{\Poly k^0(G,\T)}=\card{\Aug/\Aug^{k+1}}=p^{\sum_{r\in\Ie}\ordexp kr}$. Indeed, the map
$a\mapsto\sum_{r\in\Ie}\rep{a_r}\Qr r$ from the product is additive, as $\Qr r$ has order
$p^{\ordexp kr}$, and bijective onto $\Poly k^0(G,\T)$ by \cref{thm:structure}(a)(1),(2); the orders
follow through it and through \cref{thm:structure}(b).

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{def:objects}] \path{CyclicProduct}, \path{HasDegreeAtMost}, \path{binomialIndices}, \path{binomialMap}, \path{layerWeight}, \path{rootDegree}, \path{orderExponent}, \path{augmentationIdeal}, \path{augmentationQuotient}, in \path{B0103/Statements/Main.lean}
\item[\cref{thm:least-degree}] \path{cor_rootDegree_group}, \path{rootSet_eq}, \path{LeastRootDegreeFiniteAbelian}, \path{leastRootDegree_mem}, \path{leastRootDegree_le}, \path{leastRootDegreeFiniteAbelian}, \path{R0240}, \path{thm_leastRootDegree}, in \path{P0033/Domain.lean}, \path{B0103/Statements/Main.lean}, \path{B0103/Main/LeastRootDegree.lean}, \path{B0103/Verify.lean}, \path{P0033/Theorems.lean}
\item[\cref{thm:structure}] \path{StructureOfPolynomialMaps}, \path{hasDegreeAtMost_foldr}, \path{foldr_replicate_append}, \path{nsmul_fwdDiff_eq}, \path{nsmul_pow_fwdDiff_foldr}, \path{nsmul_pow_sub_eq_zero}, \path{structureMap}, \path{hasDegreeAtMost_structureMap}, \path{structureMap_zero}, \path{nsmul_structureMap}, \path{nsmul_structureMap_eq}, \path{binomialMap_ne_zero}, \path{addOrderOf_structureMap}, \path{pow_nsmul_cyclicProduct}, \path{exists_sum_structureMap}, \path{nsmul_eq_zero_of_hasDegreeAtMost}, \path{exists_unique_coefficients}, \path{exists_div_unitAddCircle}, \path{roots_iff}, \path{polynomialMapStructure}, \path{coordinateMap}, \path{coordinateMap_apply}, \path{circleEmbedding}, \path{circleEmbedding_apply}, \path{circleEmbedding_injective}, \path{nsmul_coordinateMap}, \path{coordinateMap_augmentationClass}, \path{exists_coordinate}, \path{coordinateMap_injective}, \path{val_nsmul_toAddCircle_comm}, \path{single_eq_val_nsmul}, \path{pow_nsmul_single}, \path{exists_coordinateMap_eq}, \path{augmentationQuotientStructure}, \path{structureOfPolynomialMaps}, \path{ratCircleHom}, \path{ratCircleHom_coe}, \path{ratCircleHom_injective}, \path{realCharacter}, \path{realCharacter_apply}, \path{eq_zero_of_forall_quotientFunctional}, \path{R0241}, \path{thm_polynomialStructure}, in \path{B0103/Statements/Main.lean}, \path{B0103/Basic/Torsion.lean}, \path{B0103/Main/Structure.lean}, \path{B0103/Augmentation/QuotientStructure.lean}, \path{B0103/Augmentation/Duality.lean}, \path{B0103/Verify.lean}, \path{P0033/Theorems.lean}
\item[\cref{lem:criterion}] \path{hasDegreeAtMost_iff_basisDiffsVanish}, \path{basisDiffsVanish_of_diffs}, \path{BasisDiffsVanish}, \path{basisDiffsVanish_zero_iff}, \path{BasisDiffsVanish.add}, \path{BasisDiffsVanish.zero}, \path{BasisDiffsVanish.succ}, \path{BasisDiffsVanish.mono}, \path{BasisDiffsVanish.fwdDiff_generator}, \path{BasisDiffsVanish.fwdDiff}, \path{BasisDiffsVanish.foldr}, \path{eq_sum_generator}, \path{induction_generator}, \path{fwdDiff_multiFwdDiff}, \path{multiFwdDiff_eq_zero_of_hasDegreeAtMost}, in \path{B0103/Basic/Degree.lean}, \path{B0103/Main/Independence.lean}
\item[\cref{prop:binomial}] \path{nsmul_binomialMap}, \path{choose_val_succ}, \path{fwdDiff_comp_hom}, \path{iterate_fwdDiff_comp_hom}, \path{multiFwdDiff_comp_hom}, \path{binomialMap_eq}, \path{generator_apply_self}, \path{generator_apply_ne}, \path{binomialResidue_split}, \path{binomialResidue_add_generator}, \path{fwdDiff_binomialResidue}, \path{multiFwdDiff_binomialResidue}, \path{binomialResidue_zero}, \path{multiFwdDiff_binomialMap}, \path{multiFwdDiff_binomialMap_zero}, \path{hasDegreeAtMost_binomialMap}, \path{binomialMap_zero_point}, \path{mem_binomialIndices}, \path{multiFwdDiff_sum_binomialMap_zero}, \path{multiFwdDiff_sum_zsmul_binomialMap_zero}, \path{binomialMap_ne_zero}, \path{exists_eq_toAddCircle}, \path{eq_sum_binomialMap}, \path{iterate_fwdDiff_eq_neg_sum}, \path{pow_nsmul_generator}, \path{multiFwdDiff_zero_of_forall_lt_pow}, \path{eq_zero_of_forall_lt_pow}, \path{eq_of_sum_binomialMap_eq}, \path{Nat.Prime.dvd_choose_pow}, in \path{B0103/Main/Expansion.lean}, \path{B0103/Basic/Binomial.lean}, \path{B0103/Main/Structure.lean}, \path{B0103/Main/LeastRootDegree.lean}, \path{Data/Nat/Multiplicity.lean}
\item[\cref{prop:functional}] \path{groupElementPoly}, \path{monomialPoly}, \path{periodRelation}, \path{VanishesOnPeriodRelations}, \path{mapOfFunctional}, \path{groupElementPoly_zero}, \path{monomialPoly_zero}, \path{monomialPoly_single_add}, \path{exists_groupElementPoly_add_generator}, \path{fwdDiff_mul_groupElementPoly}, \path{multiFwdDiff_mul_groupElementPoly}, \path{multiFwdDiff_mapOfFunctional}, \path{multiFwdDiff_mapOfFunctional_zero}, \path{hasDegreeAtMost_mapOfFunctional}, in \path{B0103/Basic/Functional.lean}
\item[\cref{lem:pairing}] \path{ringFunctional}, \path{ringFunctional_single}, \path{augmentationMap}, \path{augmentationMap_single}, \path{mem_augmentationIdeal}, \path{differenceElement}, \path{differenceElement_mem}, \path{ringFunctional_mul_prod}, \path{sub_smul_one_mem_span}, \path{augmentationIdeal_le_span}, \path{differenceProducts}, \path{augmentationIdeal_pow_le_span}, \path{ringFunctional_eq_zero_of_mem_pow}, \path{prod_differenceElement_mem_pow}, \path{ringFunctional_add_fun}, \path{ringFunctional_zero_fun}, \path{ringFunctionalHom}, \path{ringFunctionalHom_apply}, \path{ringFunctional_one}, \path{ringFunctional_nsmul_fun}, \path{ringFunctional_sum_fun}, \path{quotientFunctional}, \path{quotientFunctional_mk}, \path{quotientFunctional_augmentationClass}, \path{quotientFunctional_characterMap}, \path{mem_augmentationIdeal_pow_one}, \path{toAugmentation}, \path{toAugmentation_of_mem}, \path{augmentationClass}, \path{characterMap}, \path{ringFunctional_characterMap}, \path{augmentationClass_eq_zero}, \path{hasDegreeAtMost_characterMap}, \path{augmentationClass_one}, \path{characterMap_zero}, in \path{B0103/Augmentation/Functional.lean}, \path{B0103/Augmentation/Duality.lean}, \path{B0103/Augmentation/Characters.lean}
\item[\cref{cor:duality}] \path{cor_duality}, \path{normalizedPolynomials}, \path{mem_normalizedPolynomials}, \path{quotientFunctional_add}, in \path{P0033/Duality.lean}, \path{P0033/Basic.lean}, \path{B0103/Augmentation/Duality.lean}
\item[\cref{prop:interpolation}] \path{nodePolynomial}, \path{nodePolynomial_monic}, \path{natDegree_nodePolynomial}, \path{remainderCoeff}, \path{remainderMonomial}, \path{remainderMap}, \path{remainderMap_monomial}, \path{remainderMap_X_pow}, \path{remainderCoeff_of_lt}, \path{X_pow_mul_remainderMap}, \path{X_pow_dvd_remainderMonomial}, \path{coeff_remainderMonomial}, \path{eval_zero_remainderMonomial}, \texttt{eval\textsubscript{2}\_aeval\_C\_X\_mul\_X}, \path{cyclotomicProduct_dvd_remainderMap}, \path{remainderMonomial_of_lt_all}, in \path{B0103/Cyclotomic/Remainder.lean}, \path{B0103/Cyclotomic/RemainderDivisibility.lean}, \path{P0033/Corollaries.lean}
\item[\cref{lem:remainder-mod-p}] \path{reducedExponent}, \path{reducedExponent_of_lt}, \path{reducedExponent_lt}, \path{reducedExponent_sub}, \path{prod_range_X_sub_C_zmod}, \path{prod_range_mul_X_sub_C_zmod}, \path{nodePolynomial_map_zmod}, \path{X_pow_modByMonic_zmod}, \path{eval_zero_remainderCoeff}, in \path{B0103/Cyclotomic/RemainderCongruence.lean}
\item[\cref{prop:lift}] \path{lowTruncation}, \path{truncationQuotient}, \path{coeff_lowTruncation}, \path{X_pow_dvd_sub_lowTruncation}, \path{C_mul_truncationQuotient}, \path{eval_zero_truncationQuotient}, \path{natDegree_shiftedCyclotomic}, \path{coeff_shiftedCyclotomic_dvd}, \path{coeff_zero_shiftedCyclotomic}, \path{liftWeight}, \path{lowerFactor}, \path{upperFactor}, \path{liftWeight_pos}, \path{low_coeff_dvd}, \path{C_mul_lowerFactor}, \path{C_mul_upperFactor}, \path{eval_zero_lowerFactor}, \path{eval_zero_upperFactor}, \path{X_pow_dvd_factor_difference}, \path{liftNumerator}, \path{X_pow_dvd_liftNumerator}, \path{liftMap}, \path{X_pow_mul_liftMap}, \path{liftMap_eq_of_X_pow_mul}, \path{liftNumerator_add}, \path{liftMap_add}, \path{liftMap_zero}, \path{liftMapHom}, \path{liftUnits}, \path{liftNodePolynomial}, \path{liftResidue}, \path{liftReduction}, \path{card_liftUnits}, \path{liftNodePolynomial_monic}, \path{natDegree_liftNodePolynomial}, \path{liftReduction_monomial}, \path{liftReduction_X_pow}, \path{liftResidue_of_lt}, \path{liftReduction_eq}, \path{X_pow_dvd_sub_liftReduction}, \path{eval_map_complex}, \path{cyclotomicProduct_dvd_liftReduction}, \path{cyclotomicProduct_dvd_liftMap}, \path{cyclotomic_prime_pow_comp_X_add_one_isEisensteinAt}, in \path{B0103/Cyclotomic/LiftMap.lean}, \path{B0103/Cyclotomic/Lift.lean}, \path{B0103/Cyclotomic/LiftDivisibility.lean}, \path{RingTheory/Polynomial/Eisenstein/IsIntegral.lean}
\item[\cref{lem:lift-coefficients}] \path{liftFactor}, \path{liftMap_X_pow_of_le}, \path{X_pow_dvd_liftMap_X_pow_of_lt}, \path{eval_zero_liftFactor}, \path{ringHom_eval_one}, \path{dvd_eval_zero_liftResidue}, \path{X_pow_dvd_of_monomials}, \path{coeff_of_monomials}, \path{X_pow_sub_liftWeight_dvd_liftMap_X_pow}, \path{X_pow_dvd_liftMap}, \path{coeff_liftMap}, \path{map_shiftedCyclotomic_zmod}, \path{eval_zero_map_zmod}, \path{liftReduction_one}, \path{eval_zero_liftMap_one_zmod}, \path{eval_zero_liftMap_X_pow_zmod}, \path{eval_zero_liftMap_zmod}, in \path{B0103/Cyclotomic/LiftOrder.lean}, \path{B0103/Cyclotomic/LiftConstant.lean}
\item[\cref{lem:iterate}] \path{liftIterate}, \path{liftIterate_add}, \path{cyclotomicProduct_dvd_liftIterate}, \path{LiftStep}, \path{applySteps}, \path{finalExponent}, \path{StepsCompatible}, \path{applySteps_add}, \path{dvd_eval_zero_applySteps}, \path{liftIterate_zero}, \path{liftIterate_succ}, \path{X_pow_dvd_liftIterate}, \path{coeff_liftIterate}, \path{eval_zero_liftIterate_zmod}, \path{applyStepsHom}, \path{applySteps_zsmul}, \path{totalWeight}, \path{X_pow_dvd_mul_coeff}, \path{X_pow_dvd_applySteps}, \path{eval_zero_eq_zero_of_X_pow_dvd}, \path{liftIterate_zero_right}, \path{applySteps_zero_right}, in \path{B0103/Construction/Steps.lean}, \path{B0103/Construction/StepOrder.lean}, \path{B0103/Construction/LiftData.lean}
\item[\cref{prop:critical}] \path{DigitsStrictMono}, \path{TailStrictMono}, \path{totalLiftCount}, \path{X_pow_succ_dvd_sub}, \path{eval_zero_applySteps_X_pow}, in \path{B0103/Construction/StepOrder.lean}
\item[\cref{prop:top-degree}] \path{LiftData.sum_eq_degree}, \path{sum_eq_sum_coordSupport}, \path{LiftData.remainderOrder}, \path{LiftData.remainderCoefficient}, \path{LiftData.remainder_order}, \path{LiftData.sum_remainderOrder}, \path{LiftData.sum_support_sub}, \path{LiftData.prod_remainderCoefficient}, \path{LiftData.remainderCoefficient_zmod}, \path{LiftData.decidableInIndexSet}, \path{LiftData.monomialValue_top}, \path{LiftData.monomialValue_eq_zero_of_lt}, \path{LiftData.sum_fiberwise_coordsAtDigit}, \path{remainder_order_all}, in \path{B0103/Construction/RootLiftData.lean}, \path{B0103/Construction/IndexSet.lean}, \path{B0103/Construction/Value.lean}, \path{P0033/Corollaries.lean}
\item[\cref{prop:root-maps}] \path{LiftData}, \path{coordSupport}, \path{mem_coordSupport}, \path{range'_add}, \path{sum_map_range'}, \path{prod_map_range'}, \path{X_pow_dvd_prod_coeff}, \path{tailMap}, \path{tailMap_apply}, \path{dvd_tailMap}, \path{applySteps_append_cons}, \path{LiftData.coordsAtDigit}, \path{LiftData.mem_coordsAtDigit}, \path{LiftData.Admissible}, \path{LiftData.step}, \path{LiftData.step_digit}, \path{LiftData.step_startExponent}, \path{LiftData.step_liftCount}, \path{LiftData.step_remainder}, \path{LiftData.steps}, \path{LiftData.monomialValue}, \path{LiftData.totalLift}, \path{LiftData.degree}, \path{LiftData.InIndexSet}, \path{LiftData.prefixSteps}, \path{LiftData.suffixSteps}, \path{LiftData.prefixValue}, \path{LiftData.stepsCompatible_steps}, \path{LiftData.finalExponent_steps}, \path{LiftData.digitsStrictMono_steps}, \path{LiftData.tailStrictMono_steps}, \path{LiftData.steps_split}, \path{LiftData.totalLiftCount_steps}, \path{LiftData.totalWeight_steps}, \path{LiftData.startExponent_mono}, \path{LiftData.startExponent_eq_add_sum}, \path{LiftData.startExponent_digitBound}, \path{applySteps_append}, \path{lastDigit}, \path{LiftData.step_congr}, \path{LiftData.monomialValue_eq_tailMap}, \path{LiftData.prefixSteps_congr}, \path{LiftData.suffixSteps_congr}, \path{LiftData.prefixValue_congr}, \path{LiftData.dvd_sum_monomialValue}, \path{LiftData.monomialValue_eq_zero_of_lt}, \path{LiftData.prod_fiberwise_coordsAtDigit}, \path{LiftData.eq_iff_of_support_subset}, \path{LiftData.monomialValue_zmod}, \path{LiftData.monomialValue_eq_zero_of_degree_lt}, \path{eval_zero_applySteps_zmod}, \path{monomialPoly_eq}, \path{monomial_eq_intCast_mul}, \path{monomialPoly_add}, \path{monomialPoly_single}, \path{LiftData.valueFunctional}, \path{LiftData.rootMap}, \path{LiftData.valueFunctional_monomialPoly}, \path{LiftData.polynomial_induction}, \path{LiftData.nsmul_valueFunctional}, \path{LiftData.monomialPoly_mul_periodRelation}, \path{LiftData.valueFunctional_mul_periodRelation}, \path{LiftData.vanishesOnPeriodRelations_valueFunctional}, \path{LiftData.multiFwdDiff_rootMap_zero}, \path{LiftData.rootMap_zero}, \path{LiftData.nsmul_rootMap}, \path{LiftData.hasDegreeAtMost_rootMap}, \path{LiftData.toAddCircle_pow_mul}, \path{LiftData.nsmul_toAddCircle}, \path{LiftData.nsmul_multiFwdDiff_rootMap_top}, \path{LiftData.nsmul_rootMap_eq}, in \path{B0103/Construction/LiftData.lean}, \path{B0103/Construction/Steps.lean}, \path{B0103/Construction/Value.lean}, \path{B0103/Construction/IndexSet.lean}, \path{B0103/Construction/StepOrder.lean}, \path{B0103/Construction/RootMap.lean}
\item[\cref{cor:root-maps}] \path{initialLayer}, \path{activeCoords}, \path{maxDigit}, \path{rootLiftCount}, \path{rootStartExponent}, \path{rootDigit}, \path{rootLiftData}, \path{mem_activeCoords}, \path{activeCoords_mono}, \path{maxDigit_mono}, \path{log_le_maxDigit}, \path{exists_eq_maxDigit}, \path{initialLayer_le}, \path{initialLayer_le_sub}, \path{log_lt_of_mem}, \path{one_le_initialLayer}, \path{exists_initialLayer}, \path{maxDigit_lt}, \path{rootStartExponent_zero}, \path{rootStartExponent_succ}, \path{initialLayer_le_rootStartExponent}, \path{rootStartExponent_eq}, \path{rootStartExponent_log_le}, \path{rootStartExponent_sup}, \path{rootDigit_spec_of_le}, \path{log_le_rootDigit}, \path{rootDigit_spec}, \path{sum_rootLiftCount_mul}, \path{layerWeight_eq_zero}, \path{layerWeight_eq}, \path{rootLiftData_admissible}, \path{rootLiftData_startExponent_zero}, \path{rootLiftData_startExponent_digitBound}, \path{rootLiftData_totalLift}, \path{rootLiftData_degree}, \path{rootMapOf}, \path{hasDegreeAtMost_rootMapOf}, \path{rootMapOf_zero}, \path{nsmul_rootMapOf}, \path{nsmul_rootMapOf_eq}, \path{diffs_rootMapOf}, \path{signedRootMap}, \path{hasDegreeAtMost_signedRootMap}, \path{signedRootMap_zero}, \path{nsmul_signedRootMap}, \path{nsmul_signedRootMap_of_lt}, \path{nsmul_signedRootMap_eq}, in \path{B0103/Construction/RootLiftData.lean}, \path{B0103/Main/Independence.lean}, \path{B0103/Main/Expansion.lean}
\item[\cref{lem:matched}] \path{rootStartExponent_mono}, \path{rootDigit_eq}, \path{exists_digitMatched}, \path{IsDigitMatched}, \path{IsLeastCoordOfDigit}, \path{isLeastCoordOfDigit_iff}, \path{exists_leastCoordOfDigit}, in \path{B0103/Construction/RootLiftData.lean}
\item[\cref{prop:leading}] \path{reducedExponent_add_mul}, \path{eq_of_reducedExponent_eq}, \path{le_of_reducedExponent_eq}, \path{lt_mul_pow_rootDigit}, \path{leadingExponent}, \path{reducedExponent_leadingExponent}, \path{leadingExponent_eq_zero}, \path{weightedSum}, \path{exists_leastCoordOfDigit_all}, \path{sum_coordsAtDigit_leadingExponent_all}, \path{leadingExponent_inIndexSet_all}, \path{weighted_coordsAtDigit_le_all}, \path{weightedSum_le_all}, in \path{B0103/Construction/RootLiftData.lean}, \path{B0103/Construction/Leading.lean}, \path{P0033/Leading.lean}
\item[\cref{prop:recover}] \path{rootLiftCount_eq_of_pos}, \path{rootLiftCount_eq}, \path{eq_of_leadingExponent_eq}, in \path{B0103/Construction/Leading.lean}
\item[\cref{thm:no-cancellation}] \path{toAddCircle_intCast_ne_zero}, \path{exists_top_diff_ne_zero}, \path{exists_diff_ne_zero}, \path{exists_indexSet_unique}, \path{rootDegree_le_of_hasDegreeAtMost}, in \path{B0103/Main/Independence.lean}, \path{B0103/Main/LeastRootDegree.lean}
\item[\cref{prop:expansion}] \path{exists_expansion}, \path{nsmul_expansion}, \path{digits_eq_of_sum_eq}, \path{cor_expansion_unique}, \path{cor_expansion_degree}, in \path{B0103/Main/Expansion.lean}, \path{B0103/Main/LeastRootDegree.lean}, \path{P0033/Expansion.lean}
\item[\cref{cor:shifted-roots}] \path{cor_shiftedExpansion_exists}, \path{cor_shiftedExpansion_unique}, \path{cor_shiftedRoot_least}, \path{cor_shiftedRoot_least_mul}, \path{sum_Icc_shift}, \path{smul_expansion_shift}, \path{digits_eq_of_sum_eq}, \path{coprimeRoots_all}, in \path{P0033/Expansion.lean}
\item[\cref{lem:order-exponent}] \path{rootDegree_orderExponent_le}, \path{le_orderExponent_iff}, \path{one_le_liftWeight}, \path{rootDegree_mono}, \path{le_rootDegree_add}, \path{initialLayer_le}, \path{initialLayer_le_sub}, in \path{B0103/Main/Structure.lean}, \path{B0103/Construction/RootLiftData.lean}
\item[\cref{prop:relations}] \path{structureMap}, \path{dvd_of_sum_zsmul_eq_zero}, in \path{B0103/Main/Structure.lean}
\item[\cref{cor:exponent}] \path{cor_annihilator}, \path{cor_exponent}, \path{cor_orderExponent_pos}, \path{cor_factorCount}, \path{cor_coprimeRoots}, \path{normalizedPolynomials}, \path{rootDegree_one}, \path{cor_annihilator_unordered}, \path{cor_exponent_unordered}, \path{cor_rootDegree_lower}, \path{cor_orderExponent_upper}, \path{cor_maxOrderExponent}, \path{cor_exponent_value}, in \path{P0033/Groups.lean}, \path{P0033/Basic.lean}, \path{P0033/Exponent.lean}
\end{itemize}
\end{small}

%% file: refs.bib
@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0103 at commit 05bd1f2f},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{TaoZiegler2012,
  author      = {Tao, Terence and Ziegler, Tamar},
  title       = {The inverse conjecture for the {Gowers} norm over finite fields in low characteristic},
  journal     = {Annals of Combinatorics},
  volume      = {16},
  number      = {1},
  pages       = {121--188},
  year        = {2012},
  doi         = {10.1007/s00026-011-0124-3},
  eprint      = {1101.1469},
  eprinttype  = {arxiv},
  eprintclass = {math.CO},
  note        = {Page numbers refer to arXiv:1101.1469v2}
}

@misc{JamneshanShalomTao2026,
  author      = {Jamneshan, Asgar and Shalom, Or and Tao, Terence},
  title       = {Polynomial towers and inverse {Gowers} theory for bounded-exponent groups},
  year        = {2026},
  eprint      = {2601.00961},
  eprinttype  = {arxiv},
  eprintclass = {math.DS},
  version     = {2},
  doi         = {10.48550/arXiv.2601.00961}
}

@article{Schauz2014,
  author      = {Schauz, Uwe},
  title       = {Classification of polynomial mappings between commutative groups},
  journal     = {Journal of Number Theory},
  volume      = {139},
  pages       = {1--28},
  year        = {2014},
  doi         = {10.1016/j.jnt.2013.12.010},
  eprint      = {1212.5522},
  eprinttype  = {arxiv},
  note        = {Page numbers refer to arXiv:1212.5522v3}
}

@article{Hrycaj1987,
  author      = {Hrycaj, Jordan},
  title       = {Polynomial mappings of finitely generated {$\mathbb{Z}$}-modules},
  journal     = {Journal of Number Theory},
  volume      = {26},
  number      = {3},
  pages       = {308--324},
  year        = {1987},
  doi         = {10.1016/0022-314X(87)90087-4}
}

@thesis{Mahammed1975,
  author      = {Mahammed, Norreddine},
  title       = {{$K$}-th\'eorie des formes sph\'eriques},
  type        = {Th\`ese de Docteur \`es Sciences Math\'ematiques},
  institution = {Universit\'e des Sciences et Techniques de Lille},
  year        = {1975},
  url         = {https://pepite-depot.univ-lille.fr/LIBRE/Th_Num/1975/50376-1975-117.pdf}
}

@article{Yanagida1976,
  author      = {Yanagida, Syun-ichi},
  title       = {The additive structure of {$G^*(L^n(p^k))$}},
  journal     = {Osaka Journal of Mathematics},
  volume      = {13},
  number      = {3},
  pages       = {523--536},
  year        = {1976},
  doi         = {10.18910/11698}
}
